\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs}
\usepackage{xcolor,array}
\definecolor{link}{HTML}{124E6B}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksdepth=3,
  pdfauthor={Chung Pang Mok and Satyabrat Sahoo},
  pdftitle={Beal's conjecture over quadratic fields}]{hyperref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}
\newcommand{\p}{\mathfrak p}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\file}[1]{{\small\texttt{#1}}}

\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{Spectral input}
\newtheorem*{defn}{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\begin{document}

\title{\large Beal's conjecture over quadratic fields}
\author{Chung Pang Mok}
\address[Chung Pang Mok]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China}
\email{cpmok@simis.cn}
\author{Satyabrat Sahoo}
\address[Satyabrat Sahoo]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}
\email{sahoos@simis.cn}
\thanks{Satyabrat Sahoo is the corresponding author.}
\begin{abstract}
Let \(d\ne 0,1\) be a squarefree integer and let \(R_d\) be the product
of the prime divisors of \(d\) greater than three.
We prove that \(x^p+y^q=z^r\) has no nontrivial primitive solution
in nonunits in the ring of integers of \(\Q(\sqrt d)\) if
\(\min\{p,q,r\}\ge\lceil98+22\log R_d\rceil\).
It suffices to take all three exponents at least \(7\) for
\(d=-2,3\), at least \(8\) for \(d=6,7,13\), and at least \(12\)
for \(d=29\). For \(d=-2\) the exclusion also holds with units.
We derive a height bound by applying the order-two spectral
comparison at the twelve points of a cover. Over \(\Q(\sqrt3)\)
we first use six points to exclude exceptional slopes.
\end{abstract}
\maketitle
\thispagestyle{plain}

\section{Introduction}\label{sec:intro}

Beal's conjecture asserts that if positive integers \(x,y,z\)
satisfy the generalized Fermat equation
\begin{equation}\label{eq:beal}
                         x^p+y^q=z^r
\end{equation}
with \(p,q,r\ge3\), then \(x,y,z\) have a common prime divisor.
The triple \((p,q,r)\) is called the \emph{signature} of
\eqref{eq:beal}. The proof over the positive integers
in~\cite{B} uses a spectral height inequality for sums of
powerful integers.

Let \(K=\Q(\sqrt d)\), where \(d\ne0,1\) is squarefree, and let
\(\OO_K\) be its ring of integers. We consider \eqref{eq:beal}
over \(\OO_K\) with the three exponents varying independently.
Mok and Sahoo~\cite{MS2,MS5} proved the exclusion for nonzero
primitive solutions in nonunits with all exponents at least
four over \(\Q(\sqrt2)\) and \(\Q(\sqrt5)\). We seek a threshold
for each quadratic field and smaller thresholds for individual
fields.

\begin{defn}
A solution \((x,y,z)\in\OO_K^3\) of \eqref{eq:beal} is
\emph{nontrivial} if \(xyz\ne0\), and \emph{primitive} if
\((x,y,z)=\OO_K\). A primitive solution is \emph{in nonunits}
if each of its three bases is a nonunit.
\end{defn}

\subsection{Main results}\label{sec:mainresults}
Throughout the paper \(\log\) denotes the natural logarithm. Put
\[
       R_d=\prod_{\substack{\ell\mid d\\\ell>3}}\ell ,
\]
where \(\ell\) runs over rational primes and an empty product is one.

\begin{theorem}\label{thm:general}
For every quadratic field \(K=\Q(\sqrt d)\), the equation
\eqref{eq:beal} has no nontrivial primitive solution in nonunits if
$
                \min\{p,q,r\}\ge\left\lceil98+22\log R_d\right\rceil .
$
\end{theorem}

\begin{theorem}\label{thm:fields}
For each \(d\) in the following table, \eqref{eq:beal} has no
nontrivial primitive solution in nonunits over \(\Q(\sqrt d)\)
when \(p,q,r\ge h\).
\[
\begin{array}{c|rrrrrr}
 d & -2&3&6&7&13&29\\ \hline
 h & 7&7&8&8&8&12
\end{array}
\]
For \(d=-2\) the conclusion holds also when units are allowed.
\end{theorem}

\begin{remark}
As noted in~\cite{MS5}, the lower bound four for the exponents
fails over \(\Q(\sqrt7)\). In \(\Z[\sqrt7]\) we have
\begin{equation}\label{eq:sevenexample}
                         2^5+(\sqrt7)^4=3^4 .
\end{equation}
The absolute norms of the bases are \(4,7,9\), so this solution
is primitive and in nonunits. The least threshold in this field
is therefore between five and eight.

The nonunit condition is necessary in general even for arbitrarily
large exponents. Indeed, \(\varphi=(1+\sqrt5)/2\) is a unit and
\(\varphi^n+\varphi^{n+1}=\varphi^{n+2}\) for every \(n\ge1\).
\end{remark}

\begin{remark}
For a fixed signature, the unit action can give infinitely many
solutions from a single one. If \(l=\operatorname{lcm}(p,q,r)\)
and \(\epsilon\in\OO_K^\times\), the change
\[
    (x,y,z)\longmapsto
    \big(\epsilon^{l/p}x,\epsilon^{l/q}y,\epsilon^{l/r}z\big)
\]
preserves \eqref{eq:beal} and all three principal ideals.
The finiteness theorem of Darmon and Granville~\cite[Theorem~2 and
\S1.1]{DG} for \(1/p+1/q+1/r<1\) takes account of this action.
\end{remark}

\subsection{Related results}
The number-field \(abc\) inequality of~\cite{abc} already
gives a large-exponent bound of order \(\log R_d\) in degree two.
To see this, set \(H=h(x^p:y^q:z^r)\), where \(h\) is the
absolute logarithmic projective height, and set \(t=x^p/z^r\).
In a primitive solution a prime dividing two bases divides the
third, so the principal ideals are pairwise coprime. The
normalized logarithmic radical of \(t\) is therefore
\[
 \operatorname{rad}_K(t)=
   \frac12\sum_{\p\mid xyz}\log\N\p
   \le \frac12\log|\N_{K/\Q}(xyz)|
   \le (1/p+1/q+1/r)H ,
\]
where \(\N\p=\#(\OO_K/\p)\). Also
\(H=h(t:1-t:1)\le h(t)+\log2\) by the local triangle
inequalities. In degree two the inequality of~\cite{abc} at
slope two gives
\[
 h(t)\le 2\operatorname{rad}_K(t)+\log|\operatorname{disc}(K)|+C
\]
for an absolute constant \(C\). Hence for \(h_0=\min\{p,q,r\}>6\),
\[
 (1-6/h_0)H\le \log|\operatorname{disc}(K)|+C+\log2.
\]
A nonunit base gives \(H\ge h_0\log2/2\), and
\(|\operatorname{disc}(K)|\le24R_d\). Theorem~\ref{thm:general}
gives a much smaller additive constant, and the sharper height
bounds for individual fields allow the computations in
Theorem~\ref{thm:fields}.

For the Gaussian and Eisenstein integers see Li~\cite{Li} and
Iggulden-Schnell~\cite{IS}. Acker~\cite{Acker} gives height
bounds over imaginary quadratic fields and treats the equal-exponent
equation over \(\Q(\sqrt{-2})\). Mok and Zheng~\cite{MZ} give
an exponent bound for the equal-exponent equation over finite
abelian extensions of \(\Q\) unramified at \(3\).

\subsection{Proof strategy}
Put \(H=h(x^p:y^q:z^r)\) and write \(\N=\N_{K/\Q}\).
We use the norm bounds for the three powered terms both to
exclude large exponents and to reduce the remaining cases to
finite computations.

\begin{itemize}
 \item Write the equation as \(A=B+C\), with \(A,B,C\) the
 three powers up to sign and permutation. If \(x\) is a nonunit,
 then \(p\log2/2\le p\log|\N(x)|/2\le H\), and the other
 terms satisfy the corresponding inequalities. We may choose
 \(A\) so that its logarithmic norm \(L_A=\log|\N(A)|/2\)
 is at least \(H-\log\varphi\) in the real case and equals
 \(H\) in the imaginary case.
 \item We apply the spectral comparison to the twelve points
 above \(-B/C\) in the construction of~\cite[\S3]{B}.
 A quadratic subfield of the field generated by the slope
 restricts the possible congruence classes of a prime with
 prescribed Frobenius image. This gives the required
 restriction except for certain slopes when \(K=\Q(\sqrt3)\).
 In that case we first average over six eligible points and
 use the arithmetic of a norm-one element to exclude the
 exceptional configuration.
 \item The local estimates at odd primes and at \(2\) bound
 the losses in the twelve-point average. Each ramified prime
 \(\ell>3\) contributes at most \((\log\ell)/4\).
 Combining these estimates with the bound for \(L_A\) gives
 Theorem~\ref{thm:general} and the norm bounds used in the
 six individual fields.
 \item In the real fields, reduce the bases up to units and
 remove a common unit from two of the powered terms. The
 two real embeddings bound the relative exponent \(k\) in
 \(X\pm u^kY\), leaving a finite test on the norm of this sum.
 Over \(\Q(\sqrt{-2})\), the powers of bounded norm can be
 enumerated directly. We match the two odd terms modulo a
 power of the prime above \(2\).
\end{itemize}

\subsection*{Structure of the article}
Section~\ref{sec:height} gives the height notation, the
Frobenius condition and the spectral comparison.
Section~\ref{sec:local} computes the local contributions,
and Section~\ref{sec:exception} deals with the exceptional
slopes over \(\Q(\sqrt3)\).
Section~\ref{sec:bounds} proves the general bound and derives
the height cutoffs for the individual fields.
Sections~\ref{sec:real} and~\ref{sec:imaginary} complete
the finite exclusions. Section~\ref{sec:verify} describes
how to reproduce the calculations.

\section{Heights and the spectral comparison}\label{sec:height}

\subsection{Choosing a term}
Fix a nontrivial primitive solution and write \(A=B+C\) for any
signed rearrangement of its powers. We call \(A\) the measured term.
Write \(\N=\N_{K/\Q}\). For each embedding \(\sigma:K\hookrightarrow\mathbb C\)
put \(M_\sigma=\max\{|\sigma A|,|\sigma B|,|\sigma C|\}\).
The three terms have no common prime divisor, so all finite
contributions to their projective height vanish. Hence
\[
 H=h(A:B:C)=\frac12\sum_\sigma\log M_\sigma,\qquad
 L_X=\frac12\log|\N(X)|\quad(X=A,B,C).
\]
In particular, each term \(X=\pm x_0^e\) with nonunit base satisfies
\begin{equation}\label{eq:nonunit}
            \frac e2\log2\le \frac e2\log|\N(x_0)|=L_X\le H .
\end{equation}

\begin{lemma}\label{lem:common}
One can choose the measured term so that \(L_A\ge H-b_K\), where
\(b_K=\log\varphi\) for \(d>0\) and \(b_K=0\) for \(d<0\).
\end{lemma}
\begin{proof}
If the same term has greatest absolute value at both embeddings,
choose that term. This always occurs for \(d<0\). Otherwise the
embeddings are real. The three magnitudes at each embedding have
the property that the largest is the sum of the other two. Dividing
by \(M_\sigma\) and permuting the columns in the same way, we get
the two rows \((1,a,1-a)\), \((b,1,1-b)\). The column products are
the numbers \(\exp(2L_X-2H)\). If \(a,b<\varphi^{-2}\), then
\((1-a)(1-b)>(1-\varphi^{-2})^2=\varphi^{-2}\). Thus one product
is at least \(\varphi^{-2}\) in every case.
\end{proof}

\subsection{The twelve points}
Fix \(i^2=-1\), a primitive cube root of unity \(\zeta\), and
\(\rho=\zeta-\zeta^2\), so \(\rho^2=-3\).
For each of the twelve choices in
\begin{equation}\label{eq:cover}
 t^4=-B/C,\qquad U^3=i\frac{1+t}{1-t},\qquad
 L(U)=(1-U,\zeta-\zeta^2U),\qquad P_U=[L(U)],
\end{equation}
let \(s=(\zeta-\zeta^2U)/(1-U)\) be the slope of \(P_U\).
Since \(ABC\ne0\), we have \(t^4\ne0,1\). Thus
\(t\notin\{0,1,-1,i,-i\}\), \(U\ne0\) and \(U^3\ne\pm1\).
In particular the slopes are finite.

\begin{lemma}\label{lem:split}
Suppose \(d\ne3\). Then \(\Q(s)\) contains a square root of one
of \(-3,3,d,3d\), and the corresponding field is quadratic.
For \(d=3\) the same argument applies unless
\((1+t^4)/(1-t^4)\in\sqrt3\,\Q^\times\).
\end{lemma}
\begin{proof}
Write \(R=U^3\), \(f=-1-2s\), \(z_0=s^2+s+1\). The elements
\(a=\zeta-s\), \(b=\zeta^2-s\) satisfy
\(a=Ub\), \(a-b=\rho\), \(a+b=f\) and \(ab=z_0\ne0\).
Factoring \(a^6-b^6\) gives
\[
 c=\frac{f(f^2-z_0)(f^2-3z_0)}{z_0^3}
   =\frac{R-R^{-1}}{\rho}
   =\frac{2i}{\rho}\frac{1+t^2}{1-t^2}\in\Q(s).
\]
We have \(c\ne0\). Substitution and \(\rho^2=-3\) give
\begin{equation}\label{eq:slope}
 e=\frac{-3c^2-4}{4c}
       =i\rho\,\frac{1+t^4}{1-t^4}\in\Q(s).
\end{equation}
Write \((1+t^4)/(1-t^4)=a_0+b_0\sqrt d\) with rational coefficients.
If \(a_0 b_0\ne0\), then
\[
             \sqrt d=\frac{e^2-3(a_0^2+db_0^2)}{6a_0b_0}.
\]
If just \(b_0\) vanishes then \((e/a_0)^2=3\), and if just
\(a_0\) vanishes then \((e/b_0)^2=3d\). The latter radicand
is a rational square only when \(d=3\). Finally \(e=0\)
gives \((3c/2)^2=-3\).
\end{proof}

\subsection{The Frobenius condition}\label{sec:frobenius}
Let \(F/\Q\) be a finite Galois extension and \(s\in F\).
We say that \(s\) satisfies the \emph{Frobenius condition} over
\(F\) if there are an integer \(m>0\) and sets
\[
 \mathcal C(u)\subseteq(\Z/m\Z)^\times\quad(u\in F),\qquad
 2\#\mathcal C(u)\le\phi(m),
\]
and a finite set \(S\) of finite places of \(F\) such that,
whenever \(v\notin S\) lies above a rational prime \(\ell\),
\[
            \ell\bmod m\ \in\mathcal C\bigl(\Frob_v(s)\bigr).
\]
Here \(\phi\) is Euler's totient and \(\Frob_v\) is arithmetic
Frobenius, acting on the residue field by the \(\ell\)th power.
We may exclude the primes ramified in \(F\) and those dividing
\(m\) from this condition. All finite places, including the excluded
ones, enter the local tests in Input~\ref{in:comparison}.

\begin{lemma}\label{lem:classes}
Suppose \(\Q(s)\) contains a quadratic field \(k\). Take a positive
integer \(m\) divisible by the absolute discriminant of \(k\), and
let \(E/\Q\) be a finite Galois extension containing \(s\) and a
primitive \(m\)th root of unity. To each conjugate \(s'\) of \(s\)
one can attach a set of \(\phi(m)/2\) invertible classes modulo \(m\)
which contains \(\ell\bmod m\) whenever \(v\mid\ell\) is unramified
in \(E\), \(\ell\nmid m\) and \(\Frob_v(s)=s'\).
The same classes give the Frobenius condition over every finite
Galois extension of \(\Q\) containing \(E\).
\end{lemma}
\begin{proof}
Write \(\Delta=\operatorname{disc}(k)\) and let \(\zeta_m\)
be a primitive \(m\)th root of unity in \(E\). The Gauss sum
for the primitive quadratic character of conductor \(|\Delta|\)
and discriminant \(\Delta\) has square \(\Delta\). Hence
\(k\subseteq\Q(\zeta_{|\Delta|})\subseteq\Q(\zeta_m)\).
Write \(\sigma_a(\zeta_m)=\zeta_m^a\) for the cyclotomic
automorphism corresponding to \(a\in(\Z/m\Z)^\times\). Put
\[
 \mathcal C(\sigma s)=
 \{a\in(\Z/m\Z)^\times:\ \sigma_a|_k=\sigma|_k\}
 \qquad(\sigma\in\Gal(E/\Q)),
\]
and take the empty set for every other element. If
\(\sigma s=\sigma' s\), the two automorphisms agree on
\(\Q(s)\), hence on \(k\). This proves well-definedness.
Restriction from \(\Gal(\Q(\zeta_m)/\Q)\) onto \(\Gal(k/\Q)\)
is surjective with kernel of index two. Each nonempty set
therefore has size \(\phi(m)/2\). At the places in the statement,
\(\Frob_v(\zeta_m)=\zeta_m^\ell\), giving the required membership.

If \(F/\Q\) is finite Galois and \(F\supseteq E\), the orbit
of \(s\) is unchanged. Extend \(\mathcal C\) by the empty set
off this orbit in \(F\). At every unramified \(w\mid v\) over
\(\ell\nmid m\), the restriction of \(\Frob_w\) to \(E\) is
\(\Frob_v\), proving the last assertion.
\end{proof}

For a finite list of slopes we can take a common multiple of
the absolute discriminants of the chosen quadratic subfields.
In particular, for \(d\ne3\) one may use \(m=12|d|\) for the
whole fibre. Indeed, the discriminant of a quadratic field
generated by \(\sqrt a\), for an integral nonsquare \(a\),
divides \(4a\), and each radicand in Lemma~\ref{lem:split}
divides \(3d\). The sets \(\mathcal C\) may depend on the slope.
For \(d=3\) we shall first apply the comparison to those points
for which we have already verified the condition.

\subsection{The metric and the local coordinates}
Fix a finite Galois extension \(E/\Q\) containing \(K\), all the
points above, \(i,\zeta,\sqrt2\) and the roots of unity of the
chosen modulus. We may enlarge \(E\) whenever necessary.
At a finite place \(v\mid\ell\) put
\[
             v(\ell)=1,\qquad
             n_v=n_v(E)=\frac{[E_v:\Q_\ell]}{[E:\Q]} .
\]
We use the same letter for the extension of the valuation to
\(\mathbb C_\ell\) and put \(v(0)=+\infty\).
For a row \(y=(y_0,y_1)\ne0\) we use the norm and height
\begin{align*}
  \norm{y}^2&=\frac{|y_0|^2+|y_1|^2+|y_0+y_1|^2}{\sqrt3},\\
  h_G([y])&=\frac1{[E:\Q]}\sum_{\sigma:E\hookrightarrow\mathbb C}
        \log\norm{\sigma y}
        -\sum_{\ell}\sum_{v\mid\ell}n_v\min_j v(y_j)\log\ell.
\end{align*}
The Gram matrix has determinant one. The product formula gives
independence of the choice of \(y\).

Complete a primitive row \(\alpha\in\Z^2\) to a basis
\((\alpha,\beta)\) of determinant one. If \(P=[y]\) and
\(\det(y,\beta)\ne0\), write
\[
             y=\det(y,\beta)(\alpha+s_v\beta),\qquad
             s_v=\frac{\det(\alpha,y)}{\det(y,\beta)}.
\]
We choose this basis so that \(v(s_v)\ge0\). When we use a positive
weight, \(\alpha\) represents one of the six points \(P_\omega\)
with \(\omega^6=1\). We say that the point has type \(j\) if
\(\omega^3=(-1)^j\), \(j=0,1\). Up to sign the primitive rows and
their heights \(S_j=\log\norm{\alpha}\) are
\[
\begin{array}{ccl}
 j&\alpha&S_j\\ \midrule
 0&(0,1),\ (1,0),\ (1,-1)&\tfrac14\log(4/3)\\
 1&(2,-1),\ (1,-2),\ (1,1)&\tfrac14\log12 .
\end{array}
\]
We call the flags of type \(0\) short and those of type \(1\) long.
At weight zero we allow any integral coordinate as above.

We recall the first order estimates in the form used in~\cite{GB}.
Consider any map \(\partial:\overline{\Q}_\ell\longrightarrow\mathbb C_\ell\)
such that
\begin{align}
 v\big(\partial(a+b)-\partial a-\partial b\big)&\ge\min\{v(a),v(b)\},
 \notag\\
 v\big(\partial(ab)-a\partial b-b\partial a\big)&\ge v(a)+v(b).
 \label{eq:jet}
\end{align}
For \(a\ne0\) put \(\partial\log a=\partial a/a\).
\begin{lemma}\label{lem:derivative}
For every \(\partial\) satisfying \eqref{eq:jet} the logarithmic
derivative rules for products, quotients and integral powers hold
modulo \(\OO_{\mathbb C_\ell}\). If \(P\in\Z[X_1,\ldots,X_k]\) and
\(P(a_1,\ldots,a_k)=0\) with all \(a_j\) integral, then
\[
            \sum_{j=1}^k\frac{\partial P}{\partial X_j}
                       (a_1,\ldots,a_k)\,\partial a_j
                       \in\OO_{\mathbb C_\ell}.
\]
\end{lemma}
\begin{proof}
Taking \(a=b=0\) and then \(a=b=1\) in the product rule gives
\(\partial0=0\) and \(v(\partial1)\ge0\). The sum rule gives
integrality for the derivative of every integer. Dividing the
second relation in \eqref{eq:jet} by \(ab\ne0\) and applying it also
to \(a\cdot a^{-1}\) proves the logarithmic rules. For the last
assertion we apply both relations successively to the monomials
and their sum. Since all arguments are integral, every error
term is integral.
\end{proof}

\subsection{The comparison at one point}
We use the order-two comparison in the form of~\cite[\S2]{MS5},
based on~\cite{AH,B,GB}. We state it over an auxiliary field \(F\).
The ground field \(K\) of the original equation will enter through
the verification of its hypotheses. Set
\[
 R_0=2\int_1^4\frac{dz}{z^2}=\frac32,\qquad
 \Phi_X=\frac{69\log2-7\log3-15\log5
          -9(\gamma_{\rm E}+\log(2\pi))}{18},
\]
where \(\gamma_{\rm E}\) is Euler's constant and \(\pi\) here denotes
the circle constant.

At each place \(v\mid\ell\) choose an integral coordinate \(s_v\)
and real numbers \(c\ge0\), \(D\le c\) for which
\begin{equation}\label{eq:jetbound}
                v(s_v)\ge c,\qquad v(\partial s_v)\ge D
\end{equation}
for every \(\partial\) satisfying \eqref{eq:jet}. The following
three local tests specify the allowed gains \(g_v\). We use one
test at a time.
\begin{enumerate}
\item[\upshape(i)] For a flag of type \(j\) and a weight \(w\ge0\),
take \(g_v\le J_j(c,D,w)\), where
\begin{equation}\label{eq:gain}
 J_j(c,D,w)=\frac23\left(\int_1^4
                \min\{wz,D,2c-wz\}\frac{dz}{z^2}-S_jw\right).
\end{equation}
At weight zero any of the integral coordinates is permitted.
\item[\upshape(ii)] If \(\ell=2\), \(w=0\) and \(D=-b\le0\), take
\(g_v\le\mathcal O_2(b)=\min\{0,1/3-b/2\}\).
\item[\upshape(iii)] If \(\ell=3\), \(w=0\) and \(D=-1/2\), take
\(g_v\le-5/36\).
\end{enumerate}
We require the gains and weights to vanish outside a finite set.

\begin{inputthm}[Order-two comparison]\label{in:comparison}
For every integer \(d_0\ge1\) and \(\varepsilon>0\) there is a prime
\(M\) with the following property. Let \(F/\Q\) be a totally imaginary
Galois extension of degree at most \(d_0 M\) containing a primitive
\(M\)th root of unity, \(\zeta\) and \(\sqrt2\). Let \(y\in F^2\)
have \(y_0\ne0\), with \(y_1/y_0\) irrational and satisfying the
Frobenius condition over \(F\). For local gains as above over \(F\),
\begin{equation}\label{eq:epsilon}
       \sum_\ell\sum_{v\mid\ell}n_v(F) g_v\log\ell
             \le h_G([y])+\Phi_X+\varepsilon .
\end{equation}
\end{inputthm}

\subsection{Deduction of the spectral comparison}\label{sec:derive}

We use the spectral estimate for the profile of order two
in~\cite{GB}, with the modification of its splitting hypothesis
in~\cite{MS2,MS5}. We give the deduction of
Input~\ref{in:comparison} from this estimate, including the
role of the splitting condition and the normalization of the
local terms.

\medskip
\noindent\emph{The splitting hypothesis.}
In the original comparison, a prescribed rational function of
the slope is used to exhibit a quadratic element. In the notation
of Lemma~\ref{lem:split} the functions are \(c\) and \(4ae\)
for \(a\in\Q\), and one value is required to have square a
rational nonsquare. A suitable cyclotomic field is then used
to associate residue classes to the conjugates of the slope.
This sufficient condition can fail for our cover. Indeed,
if \(a_0b_0\ne0\) in Lemma~\ref{lem:split}, then
\[
 e^2=3(a_0^2+db_0^2)+6a_0b_0\sqrt d\notin\Q,\qquad
 e^2=\frac{(3c^2+4)^2}{16c^2}.
\]
Thus \(c^2\notin\Q\) as well. The same identity for \(e^2\)
exhibits \(\sqrt d\) in \(\Q(s)\), which gives the classes by
Lemma~\ref{lem:classes}.

If a nonzero row \(x\) satisfies \(x_1=\Frob_v(s)x_0\), then
\(x_0\ne0\), and the Frobenius condition gives
\(\ell\bmod m\in\mathcal C(x_1/x_0)\) outside the finite
exceptional set. For any set \(\mathcal A\subseteq(\Z/m\Z)^\times\)
the prime number theorem in arithmetic progressions gives
\[
 \lim_{X\to\infty}\frac1X
 \sum_{\substack{\ell\le X\\\ell\bmod m\in\mathcal A}}\log\ell
 =\frac{\#\mathcal A}{\phi(m)},
\]
with \(\ell\) running over primes. Subtraction gives the corresponding
asymptotic on intervals \((aX,bX]\) for fixed \(0<a<b\).
For fixed \(m\) these estimates hold simultaneously for the
finitely many possible sets \(\mathcal A\). In the prime contribution
for a fixed line, the bound on this proportion is \(1/2\).
This step uses membership in the sets and the bound on their
cardinality. The modification of~\cite{MS2,MS5} supplies the sets
directly at this step. The assumed cube root of unity and square
root of \(2\) are retained for the density of the embedded ring
of integers at the complex places. Indeed, the image contains
\(\Z+\sqrt2\,\Z\), which is dense in \(\mathbb R\), and its
multiple by the image of \(\zeta\), which is nonreal.
The finitely many places excepted from Frobenius detection still
enter the local comparison. The supplement includes the
modification of the source cited in~\cite{GB}.

\medskip
\noindent\emph{Local values and height.}
Fix \(F,y\) as in Input~\ref{in:comparison}. Put \(q_v=g_v\log\ell\)
for \(v\mid\ell\) and \(G=\sum_v n_v(F)q_v\), where the sum is
over the finite places. The determinant-one flag with rows
\(\alpha,\beta\) has pivot \(\det(y,\beta)\ne0\), and its slope
is \(s_v=\det(\alpha,y)/\det(y,\beta)\). The local bounds in the
comparison are bounds on \(|s_v|_v\) and \(|\partial s_v|_v\)
for all approximate derivations. With \(|a|_v=\ell^{-v(a)}\),
the approximate derivation conditions are \eqref{eq:jet} and
the two bounds are exactly \eqref{eq:jetbound}.
The penalty of the flag is \(\log\norm{\alpha}\).
The local value \(q_v\) is divided by \(\log\ell\) in the gain
test, giving \(g_v\).

For the isolated test the integral in the logarithmic variable
\(t\) is
\[
 \int_0^{\log4}\min\{w,D\exp(-t),2c\exp(-t)-w\}\,dt
     =\int_1^4\min\{wz,D,2c-wz\}\frac{dz}{z^2},
\]
where \(z=\exp t\). Subtracting the penalty times \(w\) and
dividing by \(R_0\) gives \eqref{eq:gain}. In the paired tests
at weight zero, with \(D=-b\), the lower bound for a pair of
frequencies in ratio \(\ell\) is
\[
 P_\ell(b)=\min\{0,(2-(\ell+1)b)/\ell\}
\]
before integration, as in~\cite[Lemma~5.2]{B}. At \(2\) the
lower interval \([1,2)\) has measure \(1/2\) for \(dz/z^2\).
At \(3\) the lower interval \([1,4/3)\) has measure \(1/4\),
and the unpaired interval \([4/3,3)\) has measure \(5/12\).
After division by \(R_0\) the two gains are
\[
 \frac{P_2(b)}{2R_0}=\mathcal O_2(b),\qquad
 \frac{P_3(1/2)/4-(5/12)(1/2)}{R_0}=-\frac5{36}.
\]
This accounts for the three alternatives separately.

The hexagonal quadratic form of the spectral comparison is
\[
 \frac{3|y_0|^2+|2y_1+y_0|^2}{2\sqrt3}
     =\frac{|y_0|^2+|y_1|^2+|y_0+y_1|^2}{\sqrt3}
     =\norm{y}^2 .
\]
Its height uses the logarithm of this squared norm at infinity
and the finite term
\[
       -2\sum_\ell\sum_{v\mid\ell}n_v(F)\min_j v(y_j)\log\ell .
\]
Consequently its height is \(2h_G([y])\).

\medskip
\noindent\emph{The global estimate.}
Let \(f(x)=x\log x\) for \(x>0\), and put
\(\Gamma=\gamma_{\rm E}+\log(2\pi)\). The diagonal and reflected
terms for this profile, in the notation of~\cite[\S4.2]{B}, are
\[
 \begin{aligned}
 C_P&=2\bigl(f(1)-f(1/4)-f(3/4)-(3/4)\Gamma\bigr),\\
 D_+&=f(2)-2f(5/4)+f(1/2).
 \end{aligned}
\]
The scalar contact at a rational prime \(\ell\) is
\[
 C_\ell=4\log\ell\sum_{j\ge1}\max\{0,\ell^{-j}-1/4\}.
\]
The factor \(4\) is the square of the order, and
\(\max\{0,\ell^{-j}-1/4\}\) is the length of the intersection
of \([1/4,1]\) with its dilate by \(\ell^{-j}\).
Only \(j=1\) at \(2\) and \(3\) contributes. Thus
\[
 C^0=\sum_\ell C_\ell=\log2+\tfrac13\log3,\qquad
                 \frac{C_P+D_++C^0}{2R_0}=\Phi_X.
\]
For each of the three tests the local estimate
of~\cite{GB} supplies the adjusted value
\(r_v=R_0q_v-C_\ell/2\) with the flag and weight of the test.
The normalization is \((r_v+C_\ell/2)/\log\ell=R_0g_v\),
the gain before division by the mass. The adjusted total
is \(R_0G-C^0/2\), since \(\sum_{v\mid\ell}n_v(F)=1\).

Let \(\alpha_v,w_v\) denote these flags and weights and
put \(\ell_v=\ell\) when \(v\mid\ell\). Write
\[
 W=\sum_v n_v(F)w_v\log\ell_v,\qquad
 W_\alpha=\sum_{\alpha_v=\pm\alpha} n_v(F)w_v\log\ell_v .
\]
For balanced flags, meaning \(2W_\alpha-W<R_0\) for every
primitive row \(\alpha\), the modified spectral estimate
of~\cite{GB,MS2,MS5} has the following quantifiers. For a degree
multiplier \(d_0\ge1\) and error \(R_0\varepsilon>0\), there
is a prime \(M\) such that for every totally imaginary Galois
field \(F/\Q\) of degree at most \(d_0M\) containing a primitive
\(M\)th root of unity, the estimate is
\[
 R_0G-\frac{C^0}{2}
        \le R_0 h_G([y])+\frac{C_P+D_+}{2}+R_0\varepsilon .
\]
This holds for all \(y\) satisfying the root, slope and
splitting hypotheses of Input~\ref{in:comparison}. Here the
root hypotheses require a primitive cube root of unity
and a square root of \(2\) in \(F\). The prime \(M\) is chosen
before \(F\) and \(y\). The modulus \(m\) in the splitting
condition is unrestricted. Dividing by \(R_0\) gives
\eqref{eq:epsilon} in the balanced case.

Suppose \(2W_\alpha-W\ge R_0\) for some primitive row \(\alpha\).
Put \(S_\alpha=\log\norm{\alpha}\) and set
\[
 c_v(\alpha)=
    \bigl(v(\det(\alpha,y))-\min_j v(y_j)\bigr)\log\ell_v .
\]
The determinant is nonzero since the slope of \(y\) is irrational.
We have \(c_v(\alpha)\ge0\) by integrality of \(\alpha\).
The product formula and the determinant inequality for a
Gram matrix of determinant one give
\[
 \sum_v n_v(F)c_v(\alpha)\le h_G([y])+S_\alpha .
\]
Indeed \(|\det(\alpha,\sigma y)|\le\norm{\alpha}\norm{\sigma y}\)
at each complex embedding \(\sigma\). Every nonzero integral
row has positive penalty, since the minimum of the squared
hexagonal norm on such rows is \(2/\sqrt3>1\).

If \(\alpha_v=\pm\alpha\), the pivot has valuation
\(\min_j v(y_j)\), because the basis is unimodular and
\(s_v\) is integral. Thus \(c_v(\alpha)\ge c\log\ell_v\) for the
local parameter \(c\) in \eqref{eq:jetbound}. In the isolated
test bound the integral of the minimum by the integral of
\(2c-w_v z\) for aligned flags and by the integral of \(w_v z\)
for the other flags. The two integrals are \(R_0c-w_v\log4\)
and \(w_v\log4\). The paired tests have \(w_v=0\) and \(g_v\le0\).
Consequently all three tests give
\[
 R_0q_v\le R_0c_v(\alpha)
    -(\log4+S_\alpha)
          \bigl(2\mathbf1_{\alpha_v=\pm\alpha}-1\bigr)w_v\log\ell_v .
\]
Summation yields
\[
 R_0G\le R_0(h_G([y])+S_\alpha)
             -(\log4+S_\alpha)(2W_\alpha-W)
        \le R_0(h_G([y])-\log4).
\]
Since \(3<4\), \(5<8\), \(2\pi<8\) and \(\gamma_{\rm E}<1\),
the formula for \(\Phi_X\) gives
\(18(\Phi_X+\log4)>19\log2-9>0\).
This proves \eqref{eq:epsilon} also when balance fails,
including equality. We shall apply this comparison at each
point individually and then average.

\subsection{Application to the fourth-root cover}\label{sec:application}

\begin{proposition}\label{prop:localtest}
Suppose \(\Q(s)\) contains a quadratic subfield. At a point
\(P_U\) of \eqref{eq:cover}, the gains just described satisfy
\begin{equation}\label{eq:spectral}
 \sum_\ell\sum_{v\mid\ell}n_v g_v\log\ell
       \le h_G(P_U)+\Phi_X,\qquad \Phi_X<-0.31891 .
\end{equation}
\end{proposition}
\begin{proof}
Fix \(P_U\), a quadratic subfield \(k\subseteq\Q(s)\), and
a modulus \(m\) as in Lemma~\ref{lem:classes}. Choose \(E\)
as above with \(\zeta_m\in E\), and fix the local data over \(E\).
The number \(d_0=[E:\Q]\) may depend on the solution and the point.
It is fixed independently of \(\varepsilon\).

Given \(\varepsilon>0\), choose \(M\) by
Input~\ref{in:comparison} for this \(d_0\), and put
\(F=E(\zeta_M)\). This compositum is Galois over \(\Q\),
is totally imaginary since \(i\in E\), and satisfies
\[
 [F:\Q]\le [E:\Q][\Q(\zeta_M):\Q]=d_0(M-1)\le d_0M .
\]
It contains \(\zeta\) and \(\sqrt2\) by construction.
The row \(y=L(U)\) has first coordinate \(1-U\ne0\), and
\(s\notin\Q\) since \(k\subseteq\Q(s)\).
Lemma~\ref{lem:classes} supplies the Frobenius condition in \(F\)
with the original modulus \(m\). No relation between \(m\)
and the auxiliary prime \(M\) is required.

At \(w\mid v\mid\ell\) retain the basis, weight and gain chosen
at \(v\). An embedding of \(F\) inducing \(w\) restricts to an
embedding of \(E\) inducing \(v\). Two such embeddings of \(E\)
differ by an automorphism \(\tau\) of \(\overline{\Q}_\ell\) over
\(\Q_\ell\), which extends isometrically to \(\mathbb C_\ell\).
The map \(\partial\mapsto\tau^{-1}\circ\partial\circ\tau\)
permutes the maps satisfying \eqref{eq:jet}. Hence both
inequalities in \eqref{eq:jetbound} persist at \(w\).
The normalized weights satisfy
\[
 \sum_{w\mid v}n_w(F)
 =\frac{[E_v:\Q_\ell]}{[F:\Q]}\sum_{w\mid v}[F_w:E_v]
 =\frac{[E_v:\Q_\ell][F:E]}{[F:\Q]}
 =n_v(E).
\]
Thus the weighted total of the gains and the finite part of the
height are unchanged. Each complex embedding of \(E\) extends
to \(F\) in \([F:E]\) ways, so the mean at infinity is unchanged
as well. Applying \eqref{eq:epsilon} over \(F\) therefore bounds
the same two quantities over \(E\) for every \(\varepsilon>0\).
Letting \(\varepsilon\) tend to zero proves the comparison.

For the numerical inequality use
\(\gamma_{\rm E}>\sum_{k=1}^{n}1/k-\log(n+1)\) with \(n=65536\)
and \(\pi/4=\arctan(1/2)+\arctan(1/3)\), truncating the alternating
series after twelve terms for lower bounds. The directed logarithm
bounds of Section~\ref{sec:local} give the stated strict inequality.
The supplement checks it with rational arithmetic.
\end{proof}

\subsection{The choice of coordinates}

Fix \(v\mid\ell\), where \(\ell\) is a rational prime. In the
applications of Proposition~\ref{prop:localtest}, all the estimates
below hold for every \(\partial\) as in Lemma~\ref{lem:derivative}.
We write \(\partial\log a=(\partial a)/a\) for \(a\ne0\). The
logarithmic rules for products and quotients hold modulo integral
elements. In particular, if \(v(\partial\log a)\ge-b\) for some
\(b\ge0\), then \(v(\partial a)\ge v(a)-b\), even when the latter
bound is positive.

At weight zero, take \(V=U\) or \(1/U\) so that \(v(V)\ge0\).
We use the row \(L(V)\) or \(V L(1/V)\), respectively. If \(\ell\ne3\),
the coefficient matrix has determinant \(\rho=\zeta-\zeta^2\), up to
sign, which is a unit. Also \(\partial\zeta\) is integral by the
relation \(\zeta^2+\zeta+1=0\). One of the two entries of the row
is a unit. Dividing the other entry by this one and choosing the
sign to give a basis of determinant one, we obtain a parameter \(s_v\)
with
\[
 v(s_v)\ge0,\qquad v(\partial s_v)\ge\min\{0,v(\partial V)\}.
\]
At \(\ell=3\), we have \(v(\rho)=1/2\) and
\(v(\partial\zeta)\ge-1/2\), since \(2\zeta+1=\rho\).
If \(V\) does not reduce to \(1\), the first entry is a unit.
The ratio of the second entry to the first is
\[
 \zeta^2+\frac{\rho}{1-V}\quad\text{or}\quad
 \zeta+\frac{\rho}{V-1},
\]
respectively. Applying the quotient rule with a unit denominator
and using \(v(\partial\rho)\ge-1/2\), we get
\begin{equation}\label{eq:threechart}
             v(\partial s_v)\ge\min\{-1/2,v(\partial V)+1/2\}.
\end{equation}

For the chart at a flag write \(L(\omega)=k\alpha\), where
\(\omega^6=1\) and \(\alpha\) is a primitive integral row. Choose
\(\beta\) with \(\det(\alpha,\beta)=1\). Put
\(P=\det(L(U),\beta)\) and \(\kappa=\det((-1,-\zeta^2),\beta)\).
Taking determinants gives
\begin{equation}\label{eq:flagformula}
 P=k+\kappa(U-\omega),\qquad
 s_v=\frac{\det(\alpha,L(U))}{P}=\frac{\rho(U-\omega)}{kP}.
\end{equation}
Here \(f=v(k)\) is zero except at \(3\) on a short flag, where
\(f=1/2\), by the content of \(L(\omega)\). We shall use this
formula when \(v(U-\omega)>f\), so that \(v(P)=f\). By choosing
an entry of \(\alpha\) which is a unit at \(v\), we see that
\(\partial k\) and \(\partial\kappa\) are integral away from \(3\)
and have valuations at least \(-1/2\) at \(3\).

\subsection{Averaging over the fibre}
Write a bar for the mean over the twelve points of \eqref{eq:cover}
at a fixed embedding. Define
\[
 \delta_v=
 \begin{cases}
  \big(\min\{v(1+t),v(1-t)\}-\min\{0,v(t)\}\big)/3&\ell=2,\\
  \min\{1/2,\max\{0,v(1-U)\}\}&\ell=3,\\
  0&\ell>3,
 \end{cases}
 \qquad
 a_K=\begin{cases}
 0.368&d>0,\\
 \tfrac23\log2&d<0 .
 \end{cases}
\]
For \(g>0\) put \(G_v=\overline{g_v+\delta_v}\) and
\(\lambda_v=g\,v(A)-G_v\). We refer to \(\lambda_v\) as the loss
at \(v\) for the rate \(g\).

\begin{proposition}\label{prop:height}
If each slope in the fibre generates a field containing a quadratic
subfield, then
\begin{equation}\label{eq:height}
 gL_A < \frac H{12}+a_K+\frac14\log3-0.31891
            +\sum_\ell\sum_{v\mid\ell}n_v\lambda_v\log\ell .
\end{equation}
\end{proposition}
\begin{proof}
At a point of the fibre, choose \(\mu^3=1-t\) and use
\(y=\mu L(U)\), enlarging \(E\) if necessary.
The second entry of \(L(U)\) is \(\zeta^2(1-U)+\rho\). Hence
\begin{equation}\label{eq:content}
 \min_j v(y_j)=\frac{v(1-t)}3+\min\{v(1-U),v(\rho)\}
             =-\frac{v(C)}{12}+\delta_v .
\end{equation}
Indeed \(3v(U)=v(1+t)-v(1-t)\) and
\(\min\{0,v(1-U)\}=\min\{0,v(U)\}\).
For odd \(\ell\), \(\min\{v(1+t),v(1-t)\}=\min\{0,v(t)\}\).
At \(3\) the positive part up to \(v(\rho)=1/2\) gives the
additional correction. Finally \(4\min\{0,v(t)\}=-v(C)\) by
coprimality of \(B,C\).

The coefficient rows \((1,\zeta)\), \((-1,-\zeta^2)\) are orthogonal
for the chosen metric and have squared norm \(\sqrt3\). At an
infinite place we obtain
\[
       \norm{\mu L(U)}^2
       =\sqrt3\big(|1+t|^{2/3}+|1-t|^{2/3}\big).
\]
The term from \(C\) in \eqref{eq:content} contributes \(L_C/12\).
Distribute it over the infinite places by the product formula.
For an embedding \(\sigma\) of \(K\) put
\((a,b,c)=(|\sigma A|,|\sigma B|,|\sigma C|)/M_\sigma\).
On removing \(\log M_\sigma/12+(\log3)/4\), it remains to bound
the mean of
\begin{equation}\label{eq:arch-expression}
 \frac12\log\!\left(c^{1/6}
             (|1+t|^{2/3}+|1-t|^{2/3})\right)
\end{equation}
over the fourth roots of \(-\sigma B/\sigma C\). For every extension
of \(\sigma\) to \(E\) all four roots occur with multiplicity three,
even if the points form several Galois orbits.

For \(d<0\), concavity of \(x^{1/3}\) and
\(|1+t|^2+|1-t|^2=2(1+|t|^2)\) give
\[
 c^{1/6}(|1+t|^{2/3}+|1-t|^{2/3})
     \le 2(\sqrt b+\sqrt c)^{1/3}\le2^{4/3}.
\]
This proves the desired estimate at a complex place.

For \(d>0\) we reproduce the real estimate of
\cite[Lemma~7.2]{B} in the normalization of~\cite{MS5}.
If \(a=1\), then \(b+c=1\) and \(t^4\) is negative.
Writing \(Z\) for the expression inside the logarithm in
\eqref{eq:arch-expression}, we have
\(Z^3-3Z=2(\sqrt b+\sqrt c)\le2\sqrt2\), since
\(c|1-t^2|^2=b+c=1\).
The positive root is less than \(2.087\), and
\((\log 2.087)/2<0.368\).
Otherwise one of \(b,c\) is one and the other is \(1-a\).
Interchanging \(b,c\) and replacing \(t\) by \(1/t\) preserves
\eqref{eq:arch-expression}. Take \(c=1\) and \(b=v_0^4\),
where \(0<v_0<1\). Now \(t=\pm v_0,\pm i v_0\), and the two values
of \(Z\) are
\[
 Z_1=(1+v_0)^{2/3}+(1-v_0)^{2/3},\qquad
 Z_2=2(1+v_0^2)^{1/3}.
\]
Put \(z=((1-v_0)/(1+v_0))^{1/3}\), \(w=z/(1+z^2)\) and
\(D_0=1-3w^2+2w^3\). Substituting \(v_0=(1-z^3)/(1+z^3)\)
gives \((Z_1Z_2)^3=64(1-3w^2)/D_0^2<80\). For the inequality use
\[
 5D_0^2-4(1-3w^2)
 =5(D_0-2/3)^2+\frac49\left((30w+6)(w-2/5)^2+1/25\right)>0.
\]
Thus the mean is less than \((\log80)/12<0.368\).

Combining the infinite and finite parts of \(h_G\), we obtain
\[
 \overline{h_G(P_U)}\le \frac H{12}+a_K+\frac14\log3
        -\sum_{\ell}\sum_{v\mid\ell} n_v\overline{\delta_v}\log\ell.
\]
Average \eqref{eq:spectral} and use
\(\sum_\ell\sum_{v\mid\ell}n_v v(A)\log\ell=L_A\).
Moving the correction to the gain side gives \eqref{eq:height}.
\end{proof}

\section{Local estimates}\label{sec:local}

We follow the local calculations of~\cite[\S\S5--6]{B} and
\cite{MS2,MS5}. For related bounds at the primes above \(2\) and
\(3\) see also~\cite[Propositions~2.2--2.4]{Acker}.
Fix a lower bound \(h\ge7\) for the three exponents. The measured
term \(A\) in \(A=B+C\) can be any of the three signed powers. Put
\[
 T=0.1162675,\qquad g_7=0.11337,\qquad
 g=g_h=\frac{7g_7+(h-7)T}{h}=T-\frac{0.0202825}{h}.
\]
Thus \(1/12<g<T\). At a place \(v\mid\ell\) write
\(G_v=\overline{g_v+\delta_v}\) for the mean over the twelve points,
so that \(\lambda_v=g\,v(A)-G_v\). We shall bound \(\lambda_v\)
separately at every place. All derivative estimates below hold for
every approximate derivation in the spectral comparison.

\subsection{Weights and increments}

At weight zero the isolated test gives
\(J_j(c,D,0)=\min(0,D)/2\). For \(w>0\) and
\(1\le D/w\le (2c-D)/w\le4\), the minimum defining the integral
equals \(wz,D,2c-wz\) successively. Integration on the three intervals
gives
\begin{equation}\label{eq:localintegral}
 J_j(c,D,w)=\frac23\left[
 w\left(2+\log\frac{D(2c-D)}{4w^2}-S_j\right)-\frac c2\right].
\end{equation}
When \(D=c\) the middle interval has length zero. Put
\(a_0=0.48\) and \(a_1=0.37\). For every \(b\ge0\) we have
\begin{equation}\label{eq:localincrement}
 J_j(c+b,D+b,w+a_jb)\ge J_j(c,D,w)+bJ_j(1,1,a_j).
\end{equation}
Indeed, the minimum of the three linear forms is superadditive and
the charge \(S_jw\) is linear. Equation~\eqref{eq:localintegral} gives
\[
 J_0(1,1,a_0)>0.309778,\qquad J_1(1,1,a_1)>0.155309 .
\]
If each type occupies a quarter of the fibre, the increase in the
full mean is therefore at least \(bT\).

We record also the initial weights for the two unramified odd cases.
In the following table \(D_j=c_j-1\) and the last two columns are
strict lower bounds for \(J_j(c_j,D_j,w_j)\).
\begin{equation}\label{eq:oddtable}
\begin{array}{c|cc|cc|cc}
 \ell&c_0&c_1&w_0&w_1&J_0&J_1\\ \hline
 >3&7&7&3.342&2.539&2.122326&1.052235\\
 3&11/2&13/2&2.609&2.354&1.644864&0.971840
\end{array}
\end{equation}
For all six evaluations the breakpoints lie in \([1,4]\).
To check the decimals using rational arithmetic, write each positive
logarithm argument as \(2^k x\), \(1\le x\le2\). With
\(y=(x-1)/(x+1)\), integration of the geometric series gives
\[
 0\le\log x-2\sum_{\nu=0}^{15}\frac{y^{2\nu+1}}{2\nu+1}
 \le\frac{2y^{33}}{33(1-y^2)} .
\]
Use the same bounds at \(x=2\) for \(\log2\). Substitution in
\eqref{eq:localintegral}, taking a lower bound for the logarithmic
term and an upper bound for \(S_j\), gives the stated inequalities.

\subsection{The local integer ring}

At any unramified prime choose the usual integral generator of
\(\OO_K\), whose quadratic polynomial has discriminant prime to
\(\ell\). The polynomial rule gives an integral derivative for this
generator. Every element of \(K\) integral at \(v\) belongs to the
localization at the prime below \(v\), hence is a quotient with
integral numerator and unit denominator. Its derivative is integral
as well. Writing \(x=\ell^k a\) with \(a\) a local unit gives
\[
 v(\partial\log x)\ge-1\qquad(x\in K^\times),
\]
since \(\partial\ell\) is integral. At an odd ramified prime,
\(\pi=\sqrt d\) is a uniformizer with \(v(\pi)=1/2\).
Differentiating \(\pi^2=d\) gives \(v(\partial\pi)\ge-1/2\).
Since \(2\) is invertible here, localization gives the same bound
for the derivative of every local integer of \(K\). Removing a
power of \(\pi\) again gives the logarithmic derivative bound
\(-1\). In all cases a positive valuation of a powered term is at
least \(h\) at an unramified prime and at least \(h/2\) at a
ramified prime.

\subsection{Odd primes}

\begin{lemma}\label{lem:oddplaces}
For a place \(v\) over an odd prime \(\ell\), one can take the
following upper bounds for \(\lambda_v\).
\[
 \begin{array}{c|cc}
 &\ell\text{ unramified in }K&\ell\text{ ramified in }K\\ \hline
 \ell>3&0&1/4\\
 \ell=3&5/36&1/2
 \end{array}
\]
\end{lemma}

\begin{proof}
Suppose first that \(v(A)=0\). Choose \(W=t\) or \(1/t\) integral.
If \(W\) is a unit, differentiation of its fourth-power equation
gives \(v(\partial W)\ge0\) in the unramified case and
\(v(\partial W)\ge-1/2\) in the ramified case. Otherwise \(v(W)=m/4\)
for the positive valuation \(m\) of one of \(B,C\). The logarithmic
rule gives \(v(\partial W)\ge m/4-1\), which implies the same
respective bounds. We have \(W^4\not\equiv1\) by primitivity and
\(A=B+C\), so \(1+W\) and \(1-W\) are units. Since \(\partial i\)
is integral, the quotient rule for \(U^3=\pm i(1+W)/(1-W)\)
gives \(v(\partial(U^3))\ge\min\{0,v(\partial W)\}\).
In particular \(U^3\) is a unit and the derivative has valuation
at least \(0\) in the unramified case and \(-1/2\) in the ramified
case.

For \(\ell>3\) the same bounds hold for \(\partial U\) and for the
derivative of the weight-zero coordinate. This gives losses at most
\(0\) and \(1/4\), respectively. At \(3\) the reduction of \(U\)
cannot be \(1\), since \(U^3\equiv1\) would imply
\(W\equiv\pm i\). Here \(v(\partial U)\) is at least \(-1\) or
\(-3/2\), respectively. The weight-zero coordinate at \(3\) gives
\(v(\partial s_v)\ge-1/2\) or \(-1\), respectively. The paired
test in the first case and the isolated test in the second give the
claimed bounds. In each of these cases \(\delta_v=0\).

Now let \(v(A)=m>0\). Both \(B,C\) are units, and
\(t^4-1=-A/C\). The derivative of \(A/C\) has valuation at least
\(m-1\), so \(\partial t\) is integral. Each of the four fourth roots
of unity \(a\) is the reduction of exactly one branch of \(t\), by
separability. On that branch \(v(t-a)=m\), and
\[
                     v(\partial\log(t-a))\ge-1 .
\]
Indeed, the other three factors of \(t^4-1\) are units with integral
derivatives. For \(a=1,-1\) take \(V=1/U,U\), respectively. Then
\[
        v(V)=m/3,\qquad v(\partial V)\ge m/3-1-v(3).
\]
As \(m\ge7/2\), the weight-zero chart gives an integral derivative
away from \(3\), and at \(3\) gives a bound
\(\min\{-1/2,m/3-3/2\}=-1/2\). Thus on this half of the fibre the
corrected gains are at least \(0\) and \(-5/36\), respectively.

For \(a=\epsilon i\), \(\epsilon=\pm1\), we have
\[
 U^3+\epsilon=(i-\epsilon)\frac{t-\epsilon i}{1-t}.
\]
This has valuation \(m\) and logarithmic derivative of valuation
at least \(-1\). Write \(\eta=-\epsilon=(-1)^j\). For \(\ell>3\)
the roots of \(\omega^3=\eta\) are distinct on reduction. Exactly
one satisfies \(v(U-\omega)=m\). Since \(\partial U\) is integral,
the other two factors of \(U^3-\eta\) are units with integral
derivatives. Factoring gives \(v(\partial\log(U-\omega))\ge-1\).
The factors \(k,P,\rho\) in the flag chart are units with integral
derivatives. Hence we can take
\[
                  c=m,\qquad D=m-1,\qquad \delta_v=0.
\]

At \(3\), put \(q_0=(\eta U)^3-1\). Thus \(v(q_0)=m\) and
\(v(\partial\log q_0)\ge-1\). Lift the zero root of
\[
             X^3-\rho X^2-X=q_0/\rho^3 .
\]
The right side has valuation \(m-3/2>0\), and the derivative
of the polynomial on the left is a unit. The lifted root satisfies
\(v(X)=m-3/2\) because \(X^2-\rho X-1\) is a unit. Expanding
\((1+\rho X)^3\) shows that the three choices of \(U\) are
\(\omega(1+\rho X)\) with \(\omega^3=\eta\). In particular
\(v(U-\omega)=m-1\).

We have \(v(\partial\log\rho)\ge-1\) from \(\rho^2=-3\).
The derivative of \(q_0/\rho^3\) has valuation at least \(m-5/2\).
The polynomial rule now gives \(v(\partial X)\ge-1/2\), so the
unit \(X^2-\rho X-1\) has derivative of valuation at least \(-1/2\).
Factoring out \(X\) gives \(v(\partial\log X)\ge-1\). This bound
passes to \(U-\omega=\omega\rho X\), since \(\omega\) is a signed
cube root of unity. In the flag chart \(v(k)=v(P)=f=(1-j)/2\).
Both \(\partial k\) and \(\partial P\) have valuation at least
\(-1/2\), the latter by \(P=k+\kappa(U-\omega)\). The quotient
formula for \(s_v\) and its logarithmic derivative therefore give
\[
 c=m-\tfrac12-2f=m-\tfrac32+j,\qquad D=c-1,\qquad \delta_v=f.
\]
For the correction, the short roots \(\omega\) satisfy
\(v(1-\omega)\ge1/2\), and the long roots reduce to \(-1\).

Each flag type occupies a quarter of the fibre. If \(\ell\) is
unramified, \(m\ge h\ge7\). At \(m=7\) the two rows of
\eqref{eq:oddtable} give, respectively,
\[
 \frac{J_0+J_1}{4}>7g_7,\qquad
 -\frac5{72}+\frac18+\frac{J_0+J_1}{4}>7g_7-\frac5{36}.
\]
The \(1/8\) comes from the short quarter at \(3\).
For \(m\ge h\ge7\) take weights \(w_j+(m-7)a_j\).
By \eqref{eq:localincrement} the mean increases by at least
\((m-7)T\). Since \(m/h\ge1\),
\[
 7g_7+(m-7)T=mT-0.0202825
          \ge mT-0.0202825\,m/h=mg_h .
\]

If \(\ell>3\) ramifies, start the increments at
\((c,D,w)=(1,0,0)\). Then \(G_v\ge(m-1)T\), so
\(\lambda_v\le T<1/4\). At ramified \(3\) start at \(m=5/2\)
in the flag formulas, giving \(c=1+j\), \(D=j\) and zero initial
weight. Both initial gains vanish before correction. We obtain
\[
 G_v\ge-\frac5{72}+\frac18+(m-5/2)T,\qquad
 \lambda_v\le\frac52T+\frac5{72}-\frac18<\frac12.
\]
The starting values in these increments are parameters of \(J_j\)
and impose no condition on the valuation of an actual power.
\end{proof}

\subsection{Places above two}

\begin{lemma}\label{lem:dyadiclosses}
If \(2\) is unramified in \(K\), we may take \(\lambda_v\le1/6\)
at every \(v\mid2\). If \(2\) ramifies, let \(m\) denote the
valuation of the unique term divisible by the prime over \(2\).
The following are upper bounds for \(\lambda_v\), for any choice
of measured term.
\[
 \begin{array}{c|c|c}
 \text{range}&\text{all ramified cases}&d\equiv3\pmod4\\ \hline
 m=7/2&35/48&23/48\\
 m=9/2&29/48&17/48\\
 m\ge4,\ m\ne9/2&23/48&17/48
 \end{array}
\]
When \(h\ge24\) one may take \(\lambda_v\le0.205\) in all cases.
\end{lemma}

\begin{proof}
Suppose first that \(2\) ramifies. The residue field is \(\F_2\).
Primitivity and \(A=B+C\) show that exactly one term is even,
and \(m\in\tfrac12\Z\), \(m\ge h/2\). For even \(d\) a uniformizer
is \(\pi=\sqrt d\). For \(d\equiv3\pmod4\) take \(\pi=1+\sqrt d\),
since \(v_2(1-d)=1\). The derivative of the defining polynomial
at \(\pi\) is \(2\sqrt d\) in both cases. Since \(\OO_K=\Z[\pi]\),
the polynomial rule and localization give
\(v(\partial a)\ge-B_2\) for all integral \(a\) at \(v\) in \(K\),
where \(B_2=3/2\) for even \(d\), and \(B_2=1\) for \(d\equiv3\pmod4\).
Writing \(x=2^k\pi^\epsilon a\) with \(k\in\Z\),
\(\epsilon\in\{0,1\}\) and \(a\) a local unit gives
\[
 v(\partial\log x)\ge-e(v(x)),\qquad
 e(b)=\begin{cases}
 B_2& b\in\Z,\\
 B_2+1/2& b\notin\Z .
 \end{cases}
\]
Here \(v(\partial\log2)\ge-1\).
For unramified \(2\) put \(B_2=0\) and \(e(b)=1\) for all \(b\),
by the local integer ring calculation above. In all cases
\(v(\partial i)\ge-1\).

\smallskip
\noindent\emph{The measured term is odd.}
Choose \(W=t\) or \(1/t\) integral. If one of the other terms has
positive valuation \(m\), then \(v(W)=m/4\). Applying the logarithmic
rule to \(W^4\in K\) gives
\(v(\partial W)\ge m/4-2-e(m)\). If all three terms are units,
then \(2\) is unramified, \(W^4\not\equiv1\), and the fourth-power
equation gives \(v(\partial W)\ge-2\). In either case
\(1+W,1-W\) are units. Write \(r_0=U^3=\eta i(1+W)/(1-W)\),
where \(\eta=\pm1\). The polynomial rule gives
\[
 (1-W)\partial r_0-\eta(1+W)\partial i
            -(r_0+\eta i)\partial W\in\OO_{\mathbb C_2}.
\]
Since \(r_0+\eta i=2\eta i/(1-W)\) has valuation one and \(3U^2\)
is a unit, \(v(\partial U)\ge\min\{-1,1+v(\partial W)\}\).
Here \(\delta_v=0\). At unramified \(2\) we obtain
\(v(\partial s_v)\ge-1\) in both cases and the paired test gives
\(g_v\ge-1/6\). At ramified \(2\) that test gives
\begin{equation}\label{eq:dyadicoddcase}
 \lambda_v\le\tfrac12\max\{1,1+e(m)-m/4\}-\tfrac13.
\end{equation}
For \(B_2=3/2\) the values at \(7/2,9/2,11/2\) are
\(35/48,29/48,23/48\), respectively. At integers \(m\ge4\)
the upper bound is at most \(5/12\). For \(B_2=1\) the values at
\(7/2,9/2\) are \(23/48,17/48\), respectively, and the bound
at integers \(m\ge4\) is \(1/6\). The expression decreases weakly
along each of the two progressions. At \(m\ge12\) it is \(1/6\)
in both ramified cases.

\smallskip
\noindent\emph{The measured term is even.}
Now \(m=v(A)\ge7/2\), and \(m\ge7\) if \(2\) is unramified.
Set \(E_2=1,3/2,2\) according as \(B_2=0,1,3/2\). Thus
\(e(b)\le E_2\) for all \(b\). Lift the root zero of
\[
             z+3z^2+4z^3+2z^4=-A/(8C)
\]
and put \(t_0=1+2z\). The reduction of the polynomial on the left
is \(z+z^2\) with derivative one, and the right side has positive
valuation. Thus \(t_0^4=1-A/C\), \(v(z)=m-3\), and the polynomial
rule gives \(v(\partial z)\ge-B_2\). The factor
\(1+3z+4z^2+2z^3\) is a unit with derivative of valuation at least
\(-B_2\). Removing it from the equation gives
\(v(\partial\log z)\ge-E_2\).

For \(t=t_0,-t_0\), respectively, choose \(V=1/U,U\).
Then \(V^3=\pm iz/(1+z)\), so
\(v(V)=(m-3)/3\) and \(v(\partial\log V)\ge-E_2\).
Since \(\delta_v=1/3\), on this half of the fibre the paired test
gives
\begin{equation}\label{eq:dyadichalfgain}
 g_v+\delta_v\ge
 \mathcal O_2\big(\max\{0,E_2-(m-3)/3\}\big)+\tfrac13.
\end{equation}

For \(t=\epsilon i t_0\), \(\epsilon=\pm1\), we have
\(v(1\pm t)=1/2\). Direct expansion gives
\[
       U^3+\epsilon
           =-2z\,\frac{i(1+z)-\epsilon z}{1+2z(1+z)} .
\]
The numerator and denominator of the fraction are units and their
derivatives have valuation at least \(-\max\{1,B_2\}\). Thus
\[
 v(U^3+\epsilon)=m-2,\qquad
 v(\partial\log(U^3+\epsilon))\ge-E_2 .
\]
The polynomial rule gives
\(v(\partial U)\ge\min\{0,m-2-E_2\}\ge-1/2\).
The three roots of \(\omega^3=-\epsilon\) are distinct modulo \(v\).
For exactly one such root \(v(U-\omega)=m-2\). The other two
factors are units with derivative of valuation at least \(-1/2\),
so \(v(\partial\log(U-\omega))\ge-E_2\). In the flag chart
\(k,P,\rho\) are units with derivatives of valuation at least
\(-1/2\). Taking logarithmic derivatives before multiplying back
by \(s_v\) yields the parameters
\begin{equation}\label{eq:dyadicflags}
       c=m-2,\qquad D=m-2-E_2,\qquad \delta_v=1/6 .
\end{equation}
The two signs give one quarter of each type.

For \(E_2=1\), \eqref{eq:dyadichalfgain} gives \(1/3\).
In \eqref{eq:dyadicflags} start at \((c,D,w)=(1,0,0)\).
Using \eqref{eq:localincrement} with \(b=m-3\) gives
\(G_v\ge1/4+(m-3)T\), whence
\(\lambda_v\le3T-1/4<1/6\).

For \(E_2=3/2\) the bound in \eqref{eq:dyadichalfgain} is
nonnegative at \(m=7/2\) and at least \(1/12\) for \(m\ge4\).
The flag increments start at \(m=7/2\), where \(D=0\) and
both initial weights are zero. We obtain
\[
 G_v\ge
 \begin{cases}
 1/12&m=7/2,\\
 1/8+(m-7/2)T&m\ge4 .
 \end{cases}
\]
Thus \(\lambda_v\le(7/2)T-1/12<23/48\) in the first case and
\(\lambda_v\le(7/2)T-1/8<17/48\) in the second.

Finally let \(E_2=2\), which is also a valid weaker bound for
\(E_2=3/2\). At \(m=7/2\), \eqref{eq:dyadichalfgain} gives
\(-1/4\). The isolated flag test at weight zero gives
\(-1/4+1/6=-1/12\) after correction. Thus \(G_v\ge-1/6\), so
\(\lambda_v\le(7/2)T+1/6<35/48\). For \(m\ge4\),
\eqref{eq:dyadichalfgain} gives at least \(-1/6\), and at least
\(1/3\) when \(m\ge7\). Start the flag increments at \(m=4\),
where \((c,D,w)=(2,0,0)\). We find
\begin{equation}\label{eq:dyadicrestart}
 \lambda_v\le4g-(m-4)(T-g)-\tfrac14\mathbf1_{m\ge7}.
\end{equation}
In particular \(\lambda_v\le4T<23/48\) for \(m\ge4\).
When \(h\ge24\) we have \(m\ge h/2\ge12\), and
\eqref{eq:dyadicrestart} gives
\[
 \lambda_v\le4T-\frac{0.0202825\,m}{h}-\frac14
          \le0.20492875<0.205 .
\]
Together with \eqref{eq:dyadicoddcase} this proves the lemma.
\end{proof}

The weights and gains above can be taken to vanish outside the
places over \(6\,\operatorname{disc}(K)\,\N_{K/\Q}(ABC)\).

\section{The exceptional slopes over \texorpdfstring{\(\Q(\sqrt3)\)}{Q(sqrt 3)}}\label{sec:exception}

We now complete the verification of the Frobenius condition for
\(K=\Q(\sqrt3)\). In this field \(i\rho\in K\), so the expression
\(e=i\rho(1+t^4)/(1-t^4)\) can be rational even when the quotient
is irrational. We show that any obstruction to the quadratic
subfield argument forces an arithmetic lower bound for the height.
Six of the twelve points then suffice to contradict this bound.

The restriction to fibres arising from solutions is important.
For example, take
\[
 s=2,\qquad U=\frac{\zeta-2}{\zeta^2-2},\qquad
 R=U^3,\qquad t=\frac{R-i}{R+i}.
\]
Here \(c=-360/343\) by the formula in Lemma~\ref{lem:split},
so \(R\ne\pm1\). Also \(R\in\Q(\zeta)\) and \(i\notin\Q(\zeta)\),
so \(R\ne\pm i\). Thus \(t^4\ne0,1\), and \eqref{eq:slope} gives
\(e\in\Q\) and \(t^4=(e-i\rho)/(e+i\rho)\in\Q(\sqrt3)\).
This fibre has a rational slope. In the next proposition the
power conditions and primitivity exclude precisely the obstruction
left by the algebraic calculation.

\begin{proposition}\label{prop:exceptionalslopes}
Suppose that \(A=B+C\) is a signed rearrangement of a nontrivial
primitive solution over \(\Z[\sqrt3]\) with all exponents at least
seven. For each of the twelve points above \(-B/C\), the field
\(\Q(s)\) generated by its slope contains a quadratic subfield.
\end{proposition}

\begin{proof}
\emph{The six points.}
Write \(R=U^3\), \(f=-1-2s\), and \(z_0=s^2+s+1\). In addition to
\(c=(R-R^{-1})/\rho\) and \(e\), we use the rational function
\[
   D=\frac{f^2(f^2-3z_0)^2}{z_0^3}-2
      =R+R^{-1}=\frac{4it}{1-t^2}.
\]
Indeed, \(\zeta-s=U(\zeta^2-s)\), and the sum and product of
\(\zeta-s,\zeta^2-s\) are \(f,z_0\). Squaring the sum of their
cubes and dividing by \(z_0^3\) gives \(D+2\). We have
\[
 c=\frac{2i}{\rho}\frac{1+t^2}{1-t^2},\qquad
 3c^2+4ec+4=0,\qquad D^2=4-3c^2.
\]
If \(e\) is irrational, it generates \(K\). If \(e\in\Q\) and
\(c\) is irrational, the second identity gives a quadratic
subfield of \(\Q(s)\). If \(c\in\Q\) and \(D\) is irrational,
the last identity does the same.

Suppose then that some point has \(c,D\in\Q\). Fix a complex
embedding. Since \(2i/\rho\in K\), the first identity gives
\(t^2\in K\subset\mathbb R\). For real \(t\) the value of \(D\)
would be nonzero and purely imaginary. Thus \(t=iw\) for real
\(w\ne0\), and \(w\ne\pm1\) since \(t^4\ne1\). Now
\[
 w^2=\frac{2i/\rho-c}{2i/\rho+c}\in K,\qquad
 D=-\frac{4w}{1+w^2}\in\Q^\times .
\]
It follows that \(w\in K\). The nontrivial automorphism \(\tau\)
of \(K\) negates \(2i/\rho\), so \(\tau(w^2)=w^{-2}\). Applying
\(\tau\) to the formula for \(D\) gives \(\tau w=w^{-1}\).

Retain only \(t=w,-w\), with the three choices of \(U\) above
each. On these six points the function \(D\) takes the values
\[
                     \frac{\pm4i}{w^{-1}-w}.
\]
The denominator is nonzero and negated by \(\tau\), hence is a
rational multiple of \(\sqrt3\). Each retained slope therefore
generates a field containing \(\Q(\sqrt{-3})\).
This quadratic subfield has discriminant \(-3\), so
Lemma~\ref{lem:classes} applies
with \(m=3\) at each retained point. We may therefore use
Proposition~\ref{prop:localtest} six times. At this stage we have
no need for the hypothesis of Proposition~\ref{prop:height}
concerning the other six slopes.

\medskip
\noindent\emph{Arithmetic lower bound.}
As \(w=(1+w)/(1+\tau w)\), clearing rational denominators and
cancelling a common integer gives
\[
 w=\alpha/\alpha',\qquad \alpha=a+b\sqrt3,\qquad
 \alpha'=a-b\sqrt3,\qquad a,b\in\Z,\quad \gcd(a,b)=1.
\]
We have \(ab\ne0\) because \(w\ne\pm1\). If \(3\mid a\), replacing
\((a,b)\) by \((b,a/3)\) replaces \(w\) by \(-w\) and preserves
the retained pair. Thus we may suppose \(3\nmid a\). Write
\(M_0=a^2+3b^2\). We have
\[
 \frac{B}{C}=-w^4,\qquad
 \frac{A}{C}=1-w^4=\frac{-8abM_0\sqrt3}{(\alpha')^4}.
\]
Above each of \(2,3\) the unique prime of \(K\) is ramified and
fixed by \(\tau\). Thus \(w\) is a local unit there by \(\tau w=w^{-1}\).
Coprimality shows that \(B,C\) are both units at these primes.

Write \(A=\pm x^n\) with \(n\ge7\), and let \(m_\ell=v(A)\)
for \(v\mid\ell\), \(\ell=2,3\), using \(v(\ell)=1\).
Then \(n\mid 2m_\ell\). At \(3\), both \(\alpha'\) and \(M_0\)
are units, whence \(2m_3=1+2v_3(b)\). In particular \(n\) is odd
and \(m_3\ge7/2\). If \(a,b\) are both odd, then
\(M_0\equiv4\bmod8\) and \(a^2-3b^2\equiv6\bmod8\).
Since \(\alpha,\alpha'\) have equal valuations at \(2\), this
gives \(v(\alpha')=1/2\) and \(m_2=3+2-4(1/2)=3\).
This would imply \(n\mid6\). Hence \(a,b\) have opposite parity,
and \(M_0,\alpha,\alpha'\) are units above \(2\). It follows that
\(m_2=3+v_2(ab)\) is a positive integer divisible by the odd
integer \(n\), so \(m_2\ge7\).

The elements \(\alpha,\alpha'\) are coprime. They are units above
\(2,3\), and any other common prime would divide \(2a\) and
\(2b\sqrt3\), contrary to \(\gcd(a,b)=1\). Comparing the two
coprime fractions for \(B/C\) at every prime gives a unit \(u_0\)
with
\[
   B=-u_0\alpha^4,\qquad C=u_0(\alpha')^4,\qquad
   A=-8u_0abM_0\sqrt3 .
\]
Every prime \(\ell\mid M_0\) exceeds three and is coprime to
\(ab\). Since it is unramified, \(v(A)=v_\ell(M_0)\) is a
multiple of \(n\) at every \(v\mid\ell\). Thus \(M_0=k^n\)
for an integer \(k>1\) coprime to six, whence \(k\ge5\).
At each real embedding \(B,C\) have opposite signs, and
\(\max(|\alpha|,|\alpha'|)=|a|+\sqrt3|b|\). The unit factor
has mean logarithmic absolute value zero. Consequently
\begin{equation}\label{eq:exceptional-lower}
 H=4\log(|a|+\sqrt3|b|)>2\log M_0=2n\log k\ge14\log5>22.
\end{equation}

\medskip
\noindent\emph{The restricted average.}
Let \(G_v^{(6)}\) denote the mean of \(g_v+\delta_v\) over the
six retained points. The minimum valuation of the entries of
\(\mu L(U)\), with \(\mu^3=1-t\), is
\(-v(C)/12+\delta_v\) pointwise. At every embedding, each retained
\(t\) is real. Writing \(c_\sigma=|\sigma C|/M_\sigma\), we obtain
\[
 c_\sigma^{1/6}\bigl(|1+t|^{2/3}+|1-t|^{2/3}\bigr)\le2
\]
where \(t\) denotes its image at the embedding. For \(|t|\le1\)
this follows from concavity. For \(|t|>1\) apply the same argument
to \(1/t\) and use \(c_\sigma^{1/6}|t|^{2/3}
=(|\sigma B|/M_\sigma)^{1/6}\le1\).
Distributing the term from \(C\) over the infinite places by
the product formula and averaging the six individual spectral
inequalities therefore gives
\begin{equation}\label{eq:exceptional-average}
 \sum_\ell\sum_{v\mid\ell}n_vG_v^{(6)}\log\ell
 <\frac H{12}+\frac12\log2+\frac14\log3-0.31891 .
\end{equation}
This step needs no transitivity on the six points.

At \(v\mid2\) we have \(1+w^2=2M_0/(\alpha')^2\), so
\(v(1+w^2)=1\) and \(v(1-w^2)=m_2-1\). The valuations of
\(1+w,1-w\) are \(1,m_2-2\) in some order, since their sum is
\(2\) and the valuation of their product exceeds two. Choose
\(t_0\in\{w,-w\}\) with \(v(t_0-1)=m_2-2\), and set
\(z_2=(t_0-1)/2\). For \(W=1/U\) over \(t_0\) and \(W=U\)
over \(-t_0\),
\[
 W^3=\pm i z_2/(1+z_2),\qquad v(W)=(m_2-3)/3,\qquad
 \delta_v=1/3 .
\]
Both \(z_2\) and \(1+z_2\) belong to \(K\) and have integral
valuations, so their logarithmic derivatives have valuation at
least \(-1\) by the dyadic calculation of Section~\ref{sec:local}
for odd \(d\equiv3\bmod4\). The same bound holds for \(i\).
Thus \(v(\partial W)\ge(m_2-3)/3-1\ge0\), and the integral
chart at weight zero gives \(G_v^{(6)}\ge1/3\).

At \(v\mid3\) the valuations of \(1+w,1-w\) are \(0,m_3\), since
\(v(1+w^2)=0\) and their sum is a unit. The choice of \(W=U\)
or \(1/U\) of positive valuation gives \(v(W)=m_3/3\). By the
logarithmic derivative estimate in \(K\) at \(3\), the equation
for \(W^3\) gives \(v(\partial W)\ge m_3/3-2\). Thus the chart
with \(W\) reducing to zero satisfies
\[
          v(\partial s_v)\ge\min\{-1/2,m_3/3-3/2\}=-1/2 .
\]
Here \(\delta_v=0\), and the paired test gives
\(G_v^{(6)}\ge-5/36\).

For \(v\mid\ell>3\) with \(\ell\nmid M_0\) we have
\(v(1+w^2)\le0\). If \(v(A)>0\), the two retained roots reduce
to \(1,-1\). Choose \(W=U\) or \(1/U\) with \(v(W)>0\).
Then the estimate
\(v(\partial W)\ge v(A)/3-1\ge0\) from the unramified
calculation applies. If \(v(A)=0\), the root or its reciprocal
is integral in \(K\) with integral derivative. The expression for
\(U^3\) is a unit with integral derivative, since the integral
root or reciprocal avoids \(1,-1\) on reduction. Hence
\(G_v^{(6)}\ge0\) in either case.

Finally suppose \(\ell\mid M_0\), so
\(m=v(A)=v_\ell(M_0)\ge7\). The elements \(\alpha,\alpha'\)
are units above \(\ell\) since \(B,C\) are. Thus \(1+w^2\)
has valuation \(m\), and the two retained roots reduce to
\(i,-i\), one to each. At \(t\equiv\epsilon i\) the identity
\[
          U^3+\epsilon=(i-\epsilon)\frac{t-\epsilon i}{1-t}
\]
gives valuation \(m\) and logarithmic derivative valuation at
least \(-1\), by the factorization of \(t^4-1=-A/C\).
The flag estimates of Section~\ref{sec:local} therefore apply
with parameters \((m,m-1)\). Each flag type now accounts for
half the points. The weights at \(m=7\) in \eqref{eq:oddtable}
and the increments in \eqref{eq:localincrement} give
\[
  G_v^{(6)}\ge
       \tfrac12(2.122326+1.052235)+2(m-7)T\ge2m g_7 .
\]

We have \((|a|+\sqrt3|b|)^2\le2M_0\), so \(H\le2\log(2M_0)\).
Since \(1/3>2g_7\), the local estimates yield
\[
 \sum_\ell\sum_{v\mid\ell}n_vG_v^{(6)}\log\ell
  \ge 2g_7\log(2M_0)-\frac5{36}\log3
  \ge g_7 H-\frac5{36}\log3 .
\]
Combining with \eqref{eq:exceptional-average} gives
\[
 H<\frac{\tfrac12\log2+\tfrac7{18}\log3-0.31891}
             {0.11337-1/12}<16 ,
\]
contradicting \eqref{eq:exceptional-lower}. The last two numerical
comparisons follow from \(\log2<0.694\), \(\log3<1.099\) and
\(\log5>1.60\). This excludes the rational pair \(c,D\) and
proves the proposition.
\end{proof}

\subsection*{Conclusion for all quadratic fields}
Fix a primitive nontrivial solution with exponents at least seven
and choose any one of its three terms as \(A\). For \(d\ne3\),
Lemma~\ref{lem:split} gives a quadratic subfield of every
\(\Q(s)\), and we may take \(m=12|d|\).
For \(d=3\), Proposition~\ref{prop:exceptionalslopes} now gives
such a subfield for each of the twelve slopes. In this case take
the least common multiple of the absolute discriminants of the
chosen subfields. In either case fix \(E\) containing all the
points, \(i,\zeta,\sqrt2\) and \(\zeta_m\) as in
Section~\ref{sec:application}. This choice precedes the choice of
\(M\). Lemma~\ref{lem:classes} and Proposition~\ref{prop:localtest}
apply to every point, so Proposition~\ref{prop:height} gives the
twelve-point inequality for the chosen term. The argument can be
repeated for each of the three signed rearrangements.

\section{The general bound and the six fields}\label{sec:bounds}

Fix an integer \(h\ge7\) such that all three exponents are at
least \(h\). The preceding sections give the twelve-point
comparison for any choice of measured term.
Put
\[
 D_3=\begin{cases}
 5/36&3\nmid d,\\
 1/2&3\mid d,
 \end{cases}
 \qquad
 C(d,D_2)=a_K+\left(\frac14+D_3\right)\log3
            -0.31891+D_2\log2+\frac14\log R_d ,
\]
where \(D_2\) is an upper bound for the dyadic loss, valid for
every choice of measured term. We recall that \(a_K=0.368\) and
\(b_K=\log\varphi\) in the real case, and
\(a_K=(2/3)\log2\) and \(b_K=0\) in the imaginary case.

\begin{proposition}\label{prop:cap}
For the rate \(g_h=T-0.0202825/h\) and \(D_2\) as in
Lemma~\ref{lem:dyadiclosses}, we have
\begin{equation}\label{eq:cap}
 g_h L_A < H/12+C(d,D_2),\qquad
 H < \frac{C(d,D_2)+g_h b_K}{g_h-1/12}.
\end{equation}
The first inequality holds for every term. In particular, if
\(X=\pm x_0^n\) is a term with nonunit base, then
\(n\log|\N(x_0)|\le2H\).
\end{proposition}
\begin{proof}
The weights \(n_v\) above each rational prime sum to one.
By Lemma~\ref{lem:oddplaces} the contribution away from \(2,3\)
is at most \(\tfrac14\sum_{\ell\mid R_d}\log\ell\), since the odd
primes ramifying in \(K\) are precisely the odd prime divisors of \(d\).
The contributions at \(3\) and \(2\) are at most \(D_3\log3\)
and \(D_2\log2\). Substitute in \eqref{eq:height}. Choosing the
term of Lemma~\ref{lem:common} and using \(g_h>1/12\) gives the
second inequality. The assertion about the base follows from
\eqref{eq:nonunit}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Set \(h=\min\{p,q,r\}\) and suppose that
\(h\ge\lceil98+22\log R_d\rceil\). In particular \(h\ge24\), so
\(D_2=0.205\) is available, including when \(2\) ramifies.
The real-place cost satisfies
\[
               0.368+T\log\varphi<\tfrac23\log2.
\]
Thus in both cases \(a_K+g_h b_K\le(2/3)\log2\). Taking
\(D_3\le1/2\) in \eqref{eq:cap} gives
\[
 (g_h-1/12)H<C_*+\tfrac14\log R_d,\qquad
 C_*=(2/3+0.205)\log2+\tfrac34\log3-0.31891 .
\]
Let \(\beta=7(T-g_7)=0.0202825\) and \(\gamma=T-1/12>0\).
From \eqref{eq:nonunit} we deduce
\[
       (\gamma h-\beta)\frac{\log2}{2}
             \le (g_h-1/12)H < C_*+\tfrac14\log R_d .
\]
Solving for \(h\) yields
\begin{align*}
 h &< \frac{\beta+2C_*/\log2}{\gamma}
             +\frac{\log R_d}{2\gamma\log2}\\
   &<97.798+21.903\log R_d <98+22\log R_d .
\end{align*}
This contradicts the assumed bound. The decimal comparisons follow
from the logarithm bounds in Section~\ref{sec:local}, with
\(\varphi<1.618034\). The proof uses no assumption on the class
group of \(K\).
\end{proof}

\subsection{Bounds for individual fields}
For the fields in Theorem~\ref{thm:fields}, Table~\ref{tab:caps}
gives strict upper bounds \(H_0\) for \(H\) and integers \(b\)
with \(\exp(2H)<2^b\). In the ramified cases \(m\) is the valuation
of the unique even powered term, normalized by \(v(2)=1\).
An unrestricted row is denoted by a dash.

\begin{table}[htbp]
\centering
\caption{Height and norm bounds for the six fields}\label{tab:caps}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{rrcccrrr}
\toprule
\(d\)&\(h\)&Condition&\(D_2\)&\(D_3\)&\(R_d\)&\(H_0\)&\(b\)\\
\midrule
\(-2\)&7&---&\(35/48\)&\(5/36\)&1&35.818&104\\
3&7&\(m\ge4\)&\(17/48\)&\(1/2\)&1&39.056&113\\
3&7&\(m=7/2\)&\(23/48\)&\(1/2\)&1&41.940&122\\
6&8&\(m\ne9/2\)&\(23/48\)&\(1/2\)&1&41.447&120\\
6&8&\(m=9/2\)&\(29/48\)&\(1/2\)&1&44.297&128\\
7&8&---&\(17/48\)&\(5/36\)&7&41.549&120\\
13&8&---&\(1/6\)&\(5/36\)&13&42.365&123\\
29&12&---&\(1/6\)&\(5/36\)&29&47.652&138\\
\bottomrule
\end{tabular}
\end{table}

For \(d=-2,3,6,7\), the prime \(2\) ramifies. We have \(m\ge h/2\) and
\(2m\in\Z\). For \(d=3,7\) the sharpened column of
Lemma~\ref{lem:dyadiclosses} applies. For \(d=-2\) the largest
entry in the general ramified column suffices. For \(d=6\) we
have \(m\ge4\), and the only value requiring the larger estimate
is \(9/2\). For \(d=13,29\) the prime \(2\) is inert. At \(3\) the ramified
fields are precisely those with \(d=3,6\), and the unramified
bound applies both to split and to inert primes.

For each row we verify by rational arithmetic that
\[
 C(d,D_2)+g_h b_K < (g_h-1/12)H_0,\qquad 2H_0<b\log2 .
\]
For example, when \(d=7\) the numerator in \eqref{eq:cap} is
\[
 0.368-0.31891+\tfrac7{18}\log3+\tfrac{17}{48}\log2
       +\tfrac14\log7+g_8\log\varphi .
\]
With \(g_8=0.1137321875\), dividing by \(g_8-1/12\) gives
less than \(41.549\), and \(83.098<120\log2\).
The file \file{bounds.py} verifies both comparisons in each row.
The argument up to this point also gives the stated height bounds
when some bases are units. In particular it applies to the unit
class in the field of discriminant \(-8\).

\section{The real quadratic searches}\label{sec:real}

We now treat the five real quadratic fields in Table~\ref{tab:caps}.
Throughout this section each of the three bases is a nonunit,
as in Theorem~\ref{thm:fields}.
Fix one row of that table. Let \(h\) be the lower bound on the three
exponents and let \(b\) satisfy \(\exp(2H)<2^b\) in that row. If
\(x^e\) is one of the three terms, then
\begin{equation}\label{eq:real-input}
 h\le e<b,\qquad n=|\N(x)|\ge2,\qquad n^e<2^b.
\end{equation}
Indeed \(\log(n^e)\le 2H\), and \(n\ge2\) gives the upper bound on
\(e\). We keep the original exponents, including composite exponents.
We shall use two of the terms to compute the norm of the third.

\subsection{Representatives of the bases}

We use the basis \(1,w\) of \(\OO_K\), where \(w=\sqrt d\) for
\(d=3,6,7\) and \(w=(1+\sqrt d)/2\) for \(d=13,29\). Write
\(w^2=\tau w+\nu\). Thus \(\tau=0,\ \nu=d\) in the first three
fields, and \(\tau=1,\ \nu=(d-1)/4\) in the other two. The two
embeddings are denoted by subscripts \(+\) and \(-\), with
\((\sqrt d)_+>0\). In inequalities involving a unit \(u\) we use
its value \(u_+\).

For each field choose the unit \(u\) of the following table.
The columns \(A_0,C_0\) are bounds for the coefficients, and
\(\eta\) will be used to bound the relative unit.
\begin{equation}\label{eq:real-units}
\begin{array}{cclccc}
 d & \N(u) & u & A_0 & C_0 &\eta\\ \midrule
 3  & 1  & 2+\sqrt3     &6&3&7/2\\
 6  & 1  & 5+2\sqrt6    &6&3&6\\
 7  & 1  & 8+3\sqrt7    &9&4&6\\
 13 &-1  & 1+w           &5&5/\sqrt{13}&3\\
 29 &-1  & 2+w           &3&2&4
\end{array}
\end{equation}
Each nonzero element has a unique associate under multiplication
by \(\pm u^j\), \(j\in\Z\), satisfying
\begin{equation}\label{eq:real-reduced}
              \sqrt n\le x_+<u\sqrt n,\qquad n=|\N(x)|.
\end{equation}
Indeed, one chooses the sign to make \(x_+\) positive and scales
\(x_+/\sqrt n\) into \([1,u)\). We call this associate reduced.

For \(x=a+cw\), the lower inequality in \eqref{eq:real-reduced}
is equivalent to \(x_+\ge |x_-|\), hence to
\[
                    c\ge0,\qquad 2a+\tau c\ge0.
\]
The upper inequality means that \(u^{-1}x\) fails this test. Both
conditions can therefore be checked in integers. Moreover
\(|x_-|\le\sqrt n\), and the identities
\[
 c=\frac{x_+-x_-}{w_+-w_-},\qquad
 a=\frac{w_+x_--w_-x_+}{w_+-w_-}
\]
give
\[
  c\le\frac{u+1}{w_+-w_-}\sqrt n,\qquad
  |a|\le\frac{w_++|w_-|u}{w_+-w_-}\sqrt n .
\]
Substitution gives \(c\le C_0\sqrt n\) and \(|a|\le A_0\sqrt n\)
in each row of \eqref{eq:real-units}.

An entry is a reduced base together with its exponent. For each
\(e\) it suffices to search the resulting rectangle with \(n\)
replaced by the largest integer satisfying \(n^e<2^b\). One can
also use the larger rectangle for exponent \(h\) and test all
admissible exponents of each base. We test the reduction conditions
and \eqref{eq:real-input} using
\[
                    \N(a+cw)=a^2+\tau ac-\nu c^2 .
\]

\subsection{The choice of the two terms}

For \(d=3,6,7\) the unique prime above \(2\) has residue field
\(\F_2\). Precisely one term is even, since the three terms cannot
all be units modulo this prime and a prime dividing two would divide
all three. We pair the even term with one of the odd terms. Evenness
is detected by the parity of the norm.

Let \(m\) denote the valuation of the even term \(x^e\) with
\(v(2)=1\). Since the ramification index is two and the residue
degree one, we have \(2m=e v_2(n)\). When \(d=3\) and \(m=7/2\)
this forces \(e=7\) and \(n\equiv2\bmod4\). When \(d=6\) and
\(m=9/2\), the condition \(e\ge8\) forces \(e=9\) and
\(n\equiv2\bmod4\). The two corresponding searches restrict the
even list accordingly. In the other rows for \(d=3,6,7\) we use
the whole even list within the indicated bound.

For \(d=13,29\) we take all unordered pairs of distinct entries.
Two occurrences of the same entry would give bases with a common
nonunit divisor. The test below allows both signs and both directions
of the relative shift, so one ordering of each pair suffices.

For later use we give an ideal test for any two bases
\(x=a+cw,\ y=a'+c'w\). The lattice with columns \(x,wx,y,wy\) in
the integral basis is the ideal \((x,y)\). By the Smith normal
form its index equals the gcd of its \(2\times2\) minors. The matrix is
\[
 \begin{pmatrix}
 a&\nu c&a'&\nu c'\\
 c&a+\tau c&c'&a'+\tau c'
 \end{pmatrix}.
\]
Putting \(P=ac'-ca'\) and \(Q=a(a'+\tau c')-\nu cc'\), the four
mixed minors are \(P,Q,\tau P-Q,-\nu P\). Thus the necessary
coprimality condition is
\begin{equation}\label{eq:real-minors}
                \gcd(\N(x),\N(y),P,Q)=1 .
\end{equation}
Multiplication of either base by a unit preserves this condition.

\subsection{The relative unit}

For a pair of entries \((x,e),(y,f)\) reduce the powers once more,
writing
\[
               x^e=u^{s_x}X,\qquad y^f=u^{s_y}Y.
\]
One may multiply by the reduced base and reduce after each
multiplication, recording the number of divisions by \(u\). The
product of two reduced elements already satisfies the lower
inequality of \eqref{eq:real-reduced}, and its positive embedding
is less than \(u^2\) times the square root of its absolute norm.
Thus at most one division is needed at each multiplication.

The original bases are of the form \(\pm u^i x,\ \pm u^j y\).
After a common unit and signs are removed, the remaining term is,
up to sign,
\begin{equation}\label{eq:real-target}
 X\pm u^kY,\qquad
 k=s_y-s_x+fj-ei\equiv s_y-s_x\pmod{\gcd(e,f)}.
\end{equation}
We use both signs even when the parity of the exponents might
restrict them. Put \(l_X=\lfloor\log_2|\N(X)|\rfloor\), and define
\(l_Y\) similarly. We claim that
\begin{equation}\label{eq:real-shift}
          |k|\le 1+\left\lfloor\frac{2b-l_X-l_Y}{\eta}\right\rfloor .
\end{equation}
Indeed, let \(M_+,M_-\) be the two maxima of the absolute values of
the original terms. Both absolute values of \(\overline X u^kY\)
are bounded by \(M_+M_-=\exp(2H)\), since each is the product of
absolute values at opposite embeddings and the common unit has
absolute norm one. For \(k\ge0\), reduction gives
\[
 |X_-|u^k|Y_+|\ge u^{k-1}\sqrt{|\N(X)\N(Y)|}.
\]
For \(k<0\) use \(|X_+|u^{-k}|Y_-|\). In every row
\(u^2>2^\eta\), as follows by squaring the units in
\eqref{eq:real-units} and using \(u^4=97+56\sqrt3>2^7\)
for \(d=3\). Squaring the product estimate when \(|k|\ge1\)
gives \(\eta(|k|-1)+l_X+l_Y<2b\), proving
\eqref{eq:real-shift}. The bound also holds at \(k=0\).

\subsection{The norm of the remaining term}

For each shift in \eqref{eq:real-shift} satisfying the congruence
in \eqref{eq:real-target}, compute the two integers
\begin{equation}\label{eq:real-trace}
 W_\pm=\N(X)+\N(u)^k\N(Y)
          \pm\operatorname{Tr}_{K/\Q}(\overline X u^kY).
\end{equation}
These are the norms of \(X\pm u^kY\). A necessary condition is that
one of them belongs to
\[
 \mathcal T=\{\,\pm n^j:n\ge2,\ j\ge h,\ n^j<2^b\,\},
\]
where \(n,j\) are integers. For \(d=3,6,7\) we restrict \(n\) to
odd integers because the remaining term is odd. For \(d=13\) we
construct \(\mathcal T\) using only the norm magnitudes of the
powered entries with both signs. Every possible remaining power
has a reduced base on that list. Allowing both signs accounts also
for the norm of the common unit removed in \eqref{eq:real-target}.

We first test membership modulo \(2^{64}\). The trace in
\eqref{eq:real-trace} can be evaluated using only integer linear
forms. In fact, for \(\overline X Y=A+Cw\) and \(u^k=r+sw\),
\[
       \operatorname{Tr}_{K/\Q}(\overline X u^kY)
       =(2A+\tau C)r+\bigl(\tau A+(2\nu+\tau^2)C\bigr)s .
\]
Equivalently one can first compute \(u^kY\) and then multiply by
\(\overline X\). The following tests complete the calculation.
\begin{itemize}
 \item For \(d=3,6,13\) we use a second modulus \(P_0=10^9+7\).
 In the cases \(d=3,13\) each signed target gives a key computed
 from its two residues. The key is the bitwise exclusive or of
 the second residue with a fixed odd multiple of the first, taken
 modulo \(2^{64}\). Equal residue pairs give equal keys, so a
 collision can only retain an extra candidate. For \(d=6\) we allow
 the two residues to come from different targets. For \(d=3,6\)
 the second test tries both signs again. In particular it always
 tests the sign which gave the first match.
 \item For \(d=7,29\) we recompute the norm in arbitrary precision
 and test membership in \(\mathcal T\) exactly.
\end{itemize}
For \(d=13,29\) we apply \eqref{eq:real-minors} before testing the
shifts. In the other three fields we apply it after the norm tests.

The C++ programs use unsigned \(64\)-bit arithmetic modulo
\(2^{64}\). For \(d=29\) the Python program uses arbitrary-precision
integers and takes the low \(64\) bits by masking with \(2^{64}-1\).
For \(d=3\), \eqref{eq:real-shift} gives \(|k|\le71\), and the
program tabulates \(u^k\) for \(-100\le k\le100\). For \(d=13\)
the table extends in both directions through
\(1+\lfloor2b/3\rfloor\), which also suffices. For the second modulus the
coefficient products and their sums, with inputs reduced before
multiplication, are bounded by \(7P_0^2<2^{64}\).
In the programs for \(d=3,6\), if \(0\le a,b<P_0\), the
mathematical value of \(a+P_0\pm b\) lies in \([1,3P_0)\).
Consequently the unsigned computation modulo \(2^{64}\) yields
this exact value even when the intermediate negation of \(b\)
wraps around. Reduction modulo \(P_0\) then gives the desired
coefficient.
For \(d=3,6,13\) the exact norm powers in the lists are below
\(2^{128}\), and the programs check the quotient bound before
multiplication. The two embeddings of any intermediate product
before reduction are bounded in magnitude by \(u^2 2^{b/2}<2^{71}\)
in these three fields. The coefficient formulas and multiplication
by \(u^{-1}\) therefore fit signed \(128\)-bit arithmetic. For
\(d=7,29\) the construction of the lists uses arbitrary precision.

\subsection{Results and independent counts}

For the three fields with ramified \(2\), the first two counts in
Table~\ref{tab:real-ramified} are the sizes of the lists of entries.
The column headed \(R\) counts distinct residues of \(\mathcal T\)
modulo \(2^{64}\). The next column counts matches at this modulus,
including the choice of sign. The last column counts the possibilities
left after the second norm test and coprimality. For \(d=7\) exactly
\(243\) matches pass the exact norm test before coprimality.
\begin{table}[htbp]
\centering
\caption{Pairs of even and odd powers}\label{tab:real-ramified}
\begin{tabular}{ccrrrrr}
\toprule
 \(d\)&\(b\)&Even&Odd&\(R\)&Matches&Remaining\\ \midrule
 3 &113& \(38\,970\)&\(38\,920\)&\(101\,466\)&\(92\,156\)&0\\
 3 &122& \(33\,526\)&\(90\,442\)&\(236\,668\)&\(54\)&0\\
 6 &120& \(24\,587\)&\(24\,520\)&\(51\,664\)&\(65\,240\)&0\\
 6 &128& \(4\,463\)&\(46\,677\)&\(98\,850\)&\(88\)&0\\
 7 &120& \(27\,500\)&\(27\,402\)&\(51\,664\)&\(89\,659\)&0\\ \bottomrule
\end{tabular}
\end{table}

For \(d=13\) the list has \(44\,195\) entries and there are
\(25\,527\) distinct signed target residues modulo \(2^{64}\).
There are \(104\,170\) matches including the choice of sign.
None passes the second test. For \(d=29\) the list has \(4\,820\)
entries and \(\mathcal T\) contains \(7\,525\) positive integers
and their negatives. There are \(530\,140\) choices of a coprime
pair and a shift for which at least one sign passes the first test,
counting each such choice once. Neither sign gives an exact target
for any of these choices. Since every solution would have passed
all the corresponding tests, this proves the five real quadratic
exclusions.

We give an independent count of the entries. In these five cases
the Minkowski bound \(\sqrt{\operatorname{disc}(K)}/2\) is less
than three. For \(d=3,13\) it is less than two. For \(d=29\) the
prime \(2\) is inert, and for \(d=6,7\) the ideal of norm two is
generated by \(2+\sqrt6\) and \(3+\sqrt7\), respectively. Hence
each field has class number one.

The units in \eqref{eq:real-units} are fundamental. For \(d=3,6,7\)
a unit of norm \(-1\) is excluded modulo \(3,3,7\), respectively.
For a unit \(a+c\sqrt d>1\) of norm one we have \(a,c>0\).
The first \(c\) for which \(1+dc^2\) is a square is \(1,2,3\),
respectively. For \(d=13,29\), a unit with \(1<\epsilon_+<u\)
would satisfy
\[
 0<\epsilon_+-\epsilon_-\le\epsilon_++\epsilon_+^{-1}
                   <u+u^{-1}=\sqrt d,
\]
contrary to the difference being a multiple of \(\sqrt d\).

Consequently each nonzero integral ideal has exactly one reduced
generator. For the quadratic character \(\chi_D\) of discriminant
\(D=\operatorname{disc}(K)\), the number of ideals of norm \(n\) is
\(\sum_{j\mid n}\chi_D(j)\). Indeed for a prime power \(\ell^a\)
this gives \(a+1\) if \(\ell\) splits, \(1\) if it ramifies, and
\(1\) or \(0\) according as \(a\) is even or odd if it is inert.
These are precisely the counts obtained from the factorization of
\((\ell)\), and both functions are multiplicative. Summing these
counts over \eqref{eq:real-input} with the stated parity and
exponent restrictions reproduces the list sizes above.

\section{The field of discriminant \texorpdfstring{\(-8\)}{minus eight}}\label{sec:imaginary}

Put \(\pi=\sqrt{-2}\). Now \(\OO_K=\Z[\pi]\) and
\(\N(a+b\pi)=a^2+2b^2\), so the units are \(1,-1\).
We include them throughout this section. The two embeddings have
the same absolute values and \(H=\log\max\{|A|,|B|,|C|\}\).
The first row of Table~\ref{tab:caps} gives
\[
          \N(A),\N(B),\N(C)<2^{104}.
\]
Each powered term therefore lies in a finite disk, independently
of the signature. We give the enumeration in detail.

\subsection{The list of powers}
Identify opposite elements and choose the one with first nonzero
coefficient positive. For a nonunit \(a+b\pi\) with exponent at
least seven the base norm satisfies
\[
    2\le n=a^2+2b^2\le29\,678,
    \qquad 29\,678^7<2^{104}<29\,679^7.
\]
Take \(0\le a\le\lfloor\sqrt{29\,678}\rfloor\) and
\(|b|\le\lfloor\sqrt{(29\,678-a^2)/2}\rfloor\), with \(b>0\)
when \(a=0\). Starting at \((X,Y)=(1,0)\), apply
\[
             (X,Y)\longmapsto(aX-2bY,bX+aY).
\]
After \(j\) steps this gives the coefficients of the \(j\)th power.
For \(7\le j\le104\) with \(n^j\le2^{104}\) store the result
up to sign. The weak inequality merely enlarges the list at the
endpoint. All larger exponents of nonunits violate the norm bound.
Adjoin the single unit class represented by \(1\). When the same
term occurs more than once we retain any one base norm, since the
prime divisors of \(n^j\) are those of \(n\).

\subsection{Matching the odd terms}
The quotient by \((\pi)\) is \(\F_2\), so a primitive solution
has exactly one even term. Such a term belongs to
\[
                (\pi^7)=(8\pi)=16\Z+8\Z\pi .
\]
The other two terms can therefore be signed so that their
difference belongs to this ideal. For an odd term \(a+b\pi\)
choose the sign giving the lexicographically smaller of
\[
         (a\bmod16,b\bmod8),\qquad(-a\bmod16,-b\bmod8),
\]
using least nonnegative residues. These pairs are distinct since
\(a\) is odd. Consequently a solution gives two terms in the same
residue class, with the even term equal up to sign to their
difference. They must be distinct, since otherwise the difference
vanishes. Conversely, for purposes of exclusion it suffices to
test every unordered pair of distinct terms in one class and
look up the exact difference up to sign in the even list.

\begin{lemma}\label{lem:norm-gcd}
For any primitive nontrivial solution of \eqref{eq:beal} over a
quadratic field the three absolute base norms have gcd one.
\end{lemma}
\begin{proof}
If a rational prime \(\ell\) divides all three norms, choose, for
each base, a prime ideal above \(\ell\) dividing that base. There
are at most two prime ideals above \(\ell\). Thus one divides two
of the bases and hence also the third.
\end{proof}

The enumeration gives \(48\,665\) sign classes of terms, of which
\(24\,344\) are even. The \(24\,321\) odd classes give \(32\)
residue classes up to sign. The sum of \(\binom{s}{2}\) over their
sizes \(s\) is \(19\,941\,088\). Exactly eleven pairs give a
difference in the even list. The following table records the
least prime dividing all three base norms for each of these pairs.
\[
\begin{array}{c|rrrr}
 \text{Least common prime}&3&7&17&2731\\ \hline
 \text{Number of pairs}&7&1&1&2
\end{array}
\]
Lemma~\ref{lem:norm-gcd} excludes them all, including every possible
choice of bases representing the same powers.

\begin{proof}[Proof of Theorem~\ref{thm:fields}]
Proposition~\ref{prop:cap} and Table~\ref{tab:caps} place a
hypothetical solution in one of the enumerations of
Sections~\ref{sec:real} and \ref{sec:imaginary}. In the real
fields its two chosen bases must satisfy \eqref{eq:real-minors}
and yield a shift in \eqref{eq:real-shift} passing both norm
tests. The lists have no such pair. In the imaginary field the
odd terms would give one of the eleven differences just excluded.
\end{proof}

\section{Verification of the finite calculations}\label{sec:verify}

The Zenodo supplement~\cite{Data} contains the programs for the
height estimates and finite exclusions, together with the recorded
outputs of the searches.
The first command below checks the numerical inequalities, the
five real input counts and the complete search for \(d=-2\).
The second command also runs the five real searches and compares
their outputs with the recorded results. Run the chosen command
from that directory.
\begin{quote}\small
\begin{verbatim}
python3 -B replay.py --quick
python3 -B replay.py
\end{verbatim}
\end{quote}
The programs use Python 3.9 or later with assertions enabled.
For the full replay use a C++17 compiler such as GCC or Clang
with support for \(128\)-bit integers. The supplement lists the
programs and their parameters by field.

For \eqref{eq:oddtable}, \file{integrals.py} first partitions
\([1,4]\) at all intersections of the three affine functions in
\eqref{eq:gain}. On each subinterval \([x,y]\) it identifies the
minimum \(az+b\) at the midpoint and uses the integral
\(a\log(y/x)+b(1/x-1/y)\). This gives a second evaluation independent
of the arrangement of breakpoints in \eqref{eq:localintegral}.
For the directed logarithm bounds, reduce to \(1\le x\le2\) and
put \(u=1-1/x\). Then
\[
      0\le\log x-\sum_{j=1}^{N}\frac{u^j}{j}
          \le \frac{x u^{N+1}}{N+1}.
\]
The program uses \(N=320\) and rational arithmetic.
The file \file{bounds.py} uses the same bounds for the two
comparisons in each row of Table~\ref{tab:caps}, the exceptional
case and the constants in Theorem~\ref{thm:general}.


\end{document}